\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,microtype,array}
\usepackage{xcolor,fancyhdr}
\usepackage[hypertexnames=false,unicode]{hyperref}
\definecolor{darkink}{HTML}{142E42}
\definecolor{tealink}{HTML}{00665F}
\definecolor{slateink}{HTML}{415C70}
\definecolor{lightrule}{HTML}{A9BDBE}
\colorlet{navy}{darkink}\colorlet{ink}{darkink}
\colorlet{greenblue}{tealink}\colorlet{accent}{tealink}
\colorlet{hair}{lightrule}\colorlet{rulec}{lightrule}
\colorlet{muted}{slateink}\colorlet{soft}{slateink}
\definecolor{rust}{HTML}{983D21}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Qizheng Duan},pdftitle={A scaling law for Turán's pure power sums},pdfsubject={Preprint, 3 January 2027},pdfkeywords={Power sums, extremal polynomials, scaling limits, Fourier estimates},colorlinks=true,urlcolor=tealink,citecolor=tealink,linkcolor=tealink,hypertexnames=false}
\newtheoremstyle{deep}{7pt}{7pt}{\itshape}{}{\color{navy}\normalfont\bfseries}{.}{.45em}{}
\theoremstyle{deep}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ind}{\mathbf1}
\newcommand{\Lip}{\operatorname{Lip}}
\renewcommand{\Re}{\operatorname{Re}}

\newcommand{\mname}[1]{{\small\texttt{#1}}}
\newcommand{\barhead}[1]{\smallskip\noindent{\color{greenblue}\sffamily\bfseries#1.}\enspace}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-2.9ex \@plus -1ex \@minus -.2ex}{1.7ex \@plus .2ex}%
 {\normalfont\Large\bfseries\color{navy}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-2.3ex \@plus -.6ex \@minus -.2ex}{1.1ex \@plus .2ex}%
 {\normalfont\large\bfseries\color{navy}}}
\makeatother
\numberwithin{equation}{section}
\newcommand{\reviewhead}{%
\thispagestyle{titlepage}%
\noindent{\sffamily\small\bfseries\color{tealink}\MakeUppercase{Extremal problems in complex analysis}}\hfill
{\sffamily\small\color{slateink}Working paper}\par
\vspace{3pt}\noindent{\color{tealink}\rule{\linewidth}{0.72pt}}\par\vspace{6pt}
{\raggedright\color{darkink}\fontsize{20}{23.5}\selectfont\bfseries\noindent A scaling law for Tur\'an's pure power sums\par}
\vspace{6pt}
\noindent{\sffamily\bfseries\color{darkink}Qizheng Duan}\hfill
{\sffamily\footnotesize \href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
\vspace{1pt}
\noindent{\small School of Future Technology, University of Science and Technology of China\\
Hefei, Anhui 230026, China\enspace $\cdot$\enspace
\href{mailto:duanqizheng@mail.ustc.edu.cn}{\nolinkurl{duanqizheng@mail.ustc.edu.cn}}}\par
\vspace{7pt}\noindent{\color{lightrule}\rule{\linewidth}{0.5pt}}\par\vspace{3pt}
\begingroup\small
\noindent\textsf{\bfseries\color{tealink}Abstract.}\enspace
Let $W(n,m)$ be the least possible maximum modulus of the first
$m$ power sums of $n$ complex numbers whose largest modulus is one.
We prove that $W(n,n)$ converges. More generally, as $m\to\infty$,
$W(n,m)=L(n/m)+o(1)$ uniformly for $1\le n\le m$. The continuous,
nonincreasing function $L$ equals one exactly on $[0,1/2]$ and
attains its minimum $\rho$ only at $1$. Thus adding $o(n)$ powers
preserves the diagonal limit, while adding a fixed positive proportion
raises it. We characterize $\rho$ by a variational problem and prove
$W(n,n)>27/50$ for every $n$. At every diagonal minimizer exactly one
node has modulus one and the first $n$ power sums have equal modulus.
The proof translates cancellation of the power sums into the
vanishing of a block of coefficients and compares the resulting
problems at different dimensions.
\par\medskip\noindent\textsf{\bfseries\color{tealink}Keywords.}\enspace Power sums, extremal polynomials, scaling limits, Fourier estimates.\par
\smallskip\noindent\href{https://github.com/DamienHarry/turan-power-sums/tree/v1.1.0}{\sffamily\footnotesize Verification materials\enspace $\cdot$\enspace turan-power-sums \enspace v1.1.0}\par
\endgroup\medskip}
\renewcommand{\headrule}{\hbox to\headwidth{\color{lightrule}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{titlepage}{\fancyhead{}\renewcommand{\headrule}{}}
\begin{document}
\reviewhead
\section{The problem and the results}\label{sec:intro}
Place $n$ points in the closed unit disk, with at least one on its
boundary. How small can the first $m$ power sums be simultaneously?
How does the answer change when the observation window grows with
$n$? Write
\[
 S_k(z)=\sum_{j=1}^n z_j^k,\qquad
 W(n,m)=\min_{\substack{z\in\C^n\\\max_j |z_j|=1}}
             \max_{1\le k\le m}|S_k(z)|,\qquad R_n=W(n,n).
\]
We allow repetitions and zero entries. Throughout, $n,m\ge1$.
For $m<n$ the $n$th roots of unity give $W(n,m)=0$.
For $m\ge2n-1$ one has $W(n,m)=1$ by Cassels~\cite{Cassels}
and the tuple $(1,0,\ldots,0)$. Between these two thresholds
the minimum depends on both integers. Our first result shows that
one continuous function of their ratio describes the entire transition
as the window grows.
\begin{theorem}[Scaling law]\label{main:profile}
There is a unique continuous function \(L\colon[0,1]\to\R\) such that
\begin{equation}\label{main:uniform}
       \lim_{m\to\infty}\ \max_{1\le n\le m}
            |W(n,m)-L(n/m)|=0.
\end{equation}
The function is nonincreasing. Writing \(\rho=L(1)\), we have
\[
  R_n\longrightarrow\rho,\qquad .54\le\rho\le .6937,
\]
and for every \(b\in[0,1]\),
\[
 \rho+10^{-53}(1-b)^{12}\le L(b)\le1,\qquad
 L(b)=1\ \Longleftrightarrow\ b\le\tfrac12 .
\]
\end{theorem}

The left endpoint of the transition is classical at each fixed
dimension. Its persistence as a sharp threshold in the limit requires
a gap below one which stays positive when \(m/n<2\) stays away
from two. At the other endpoint there is a different issue.
Strictness for each finite \(n\) does not by itself rule out a flat
part of the limiting curve.

\begin{theorem}[The two ends of the transition]\label{main:ends}
For arbitrary integers \(1\le n\le m\),
\[
 W(n,m)\ge \min\{.695,\ R_n+10^{-53}(1-n/m)^{12}\}.
\]
There is an absolute \(C\ge1\) such that, when \(n\le m\le 2n-2\)
and \(d=2-m/n\),
\[
           2^{-81}d\le 1-W(n,m)\le (Cd)^{1/3}.
\]
The latter two inequalities hold for \(1-L(b)\) with
\(d=2-1/b\) throughout \(1/2\le b\le1\).
For any sequence of pairs \(1\le n\le m\) with \(m\to\infty\),
\[
       W(n,m)\longrightarrow\rho
         \quad\Longleftrightarrow\quad n/m\longrightarrow1 .
\]
\end{theorem}

Two bounds make convergence at the diagonal effective. For positive
integers \(q\), and nonnegative integers \(k\), we obtain
\begin{align}
 |R_n-\rho|&\le 5\,799\,936/q
                  &&(n\ge q^{230}),\label{main:mod}\\
 |W(n,n+k)-\rho|&\le 10^8/q
                  &&(q\ge 10^9,\ n\ge q^{1382}(k+1)).\label{main:over}
\end{align}
These rates hold for the full minimization problem. In particular,
the controls need not vary regularly with the index. Theorem~\ref{continuum:main} gives an exact criterion for
\(\rho\) in terms of a continuous complex functional on a compact
space. It also provides a quantitative test excluding smaller radii.

\begin{theorem}[Uniform lower bound]\label{main:lower}
If \(z\in\C^n\) and \(\max_j|z_j|\ge1\), then
\[
                  \max_{1\le k\le n}|S_k(z)|>27/50.
\]
\end{theorem}

\begin{theorem}[Finite rigidity]\label{main:finite}
If \(z\) attains \(R_n\), then \(|S_k(z)|=R_n\) for
\(1\le k\le n\). There is exactly one index with \(|z_j|=1\)
and none with \(z_j=0\). If \(n\ge2\), then
\(\max_{h<k\le h+n}|S_k(z)|>R_n\) for every integer \(h\ge1\).
In particular \(W(n,m)>R_n\) for \(m>n\ge2\).
\end{theorem}

A positive weighted identity gives the exact excess in the last
assertion of Theorem~\ref{main:finite} in mean square
(Theorem~\ref{finite:main}). It also proves uniqueness in a related
minimization over complex weights on fixed nodes
(Corollary~\ref{finite:fixed}).

\subsection{The limit, its value and finite extremizers}

Turán's question about a uniform positive lower bound, discussed in
his monograph~\cite[\S4]{TuranBook}, was settled by
Atkinson~\cite{Atkinson}. Biró~\cite{Biro94,BiroLower} reached
the half bound and then proved \(R_n>\eta\) with an effectively
computable absolute \(\eta>1/2\). A recent preprint of
Tanaka~\cite{Tanaka} gives the explicit value \(101/200\).
Our proof of Theorem~\ref{main:lower} uses the evolution, under
radial averaging, of the mean and second moment of certain complex
coefficient averages. The joint estimate for their derivatives and
a two-row comparison are given in Section~\ref{radial:section}.

The limit question has a separate history. Komlós, Sárközy and
Szemerédi~\cite[p.~338, after (4)]{KSS} thought it likely that
the limit existed and was equal to one. Erdős~\cite[p.~212]{Erdos}
records Turán's expectation of the value one. Cheer and
Goldston~\cite[pp.~1349--1351]{CG} discussed convergence to a
possibly different value, with numerical evidence suggesting a
decreasing sequence. Biró~\cite{BiroUpper} disproved the proposed
value one by obtaining \(\limsup R_n<1\). His addendum records
Harcos's upper estimate \(0.69368\). More recent upper bounds
include the work of Bakeas with an appendix by Pinho~\cite{Bakeas},
where the existence of the limit is explicitly raised again on
p.~9. The first assertion of Theorem~\ref{main:profile} at \(n=m\)
establishes this existence. It leaves the value of the limit and
the monotonicity of the finite sequence open.

Cassels~\cite{Cassels} and Turán~\cite{Turan56} already considered
other numbers of powers. Our normalization agrees with the quantity
\(R_n(m)\) of Cheer and Goldston~\cite[(3)]{CG}. Requiring one
specified node to equal one and leaving the others unrestricted
gives the same minimum. Indeed one can divide by a node of largest
modulus and permute. Problems in which \emph{every} node must lie on
the unit circle, or in which the first observed power is shifted,
have different feasible sets.

For the finite problem Cheer and Goldston~\cite[p.~1351, (8)]{CG}
attribute existence of an equal-modulus extremizer to Ławrynowicz.
See also his multiplier equations~\cite{Law}. They ask there whether
\emph{every} extremizer is of this form. Theorem~\ref{main:finite}
answers that question. Biró's estimate for repeated unit
nodes~\cite[Theorem~2]{Biro94} already excludes two copies of the
same unit node. Our argument excludes two different unit nodes as
well. It does not assert uniqueness of the extremizing tuple.

\subsection{Plan of the proof}
The diagonal problem imposes one equation. An observation window
of length $m\ge n$ imposes $m-n+1$. To see the difference, rotate a
unit node to $1$ and form the polynomial associated with the remaining
nodes. Its logarithmic derivative records the power sums. Conversely,
given target sums $s_1,\ldots,s_m$, the exponential
\[
 \exp\left(\sum_{j=1}^m(1-s_j)\frac{z^j}{j}\right)
\]
must have vanishing coefficients in degrees $n$ through $m$.
Lemma~\ref{prelim:control} shows that this condition also suffices
for the corresponding bound on the sums.

When $m=n$ we normalize this series at $1$. Its Fourier decay
gives a comparison of the coefficient arrays on two unrelated
meshes in the sum of absolute differences. This controls the cost of
transferring a feasible bound between dimensions.
Appendix~\ref{start:section} supplies an elementary
finite starting bound for this argument.

With additional powers, one must make a whole interval of
coefficients vanish. Section~\ref{overrun:section} treats a
sublinear increase by preserving long blocks of equal controls.
Section~\ref{comm:section} treats an arbitrary interior ratio by
a smooth coefficient cutoff. Its effect on the logarithmic
derivative has a rough linear term and a regular remainder.
Comparing different cutoffs on the source polynomial controls the
extra powers at the right endpoint. Together the two constructions
give \eqref{main:uniform}.

Sections~\ref{rise:section}--\ref{linear:section} quantify the
two ends of the transition. A holomorphic variation makes a
deficit in a triangle inequality visible in the minimum. At the
other end we estimate the top coefficient of a product and build a
polynomial with two small perturbations. The finite rigidity and
radial lower bound arguments can be read independently after
Section~\ref{sec:prelim}.

\section{From powers to coefficients}\label{sec:prelim}

Compactness gives the minimum defining \(W\), and
\((1,0,\ldots,0)\) shows \(W\le1\). Adding zero nodes cannot
increase the minimum. Observing additional powers cannot decrease
it. In this section \(z\) also denotes the indeterminate in a
formal power series, where no tuple is in use.

Given complex controls \(s_j\) put
\begin{equation}\label{prelim:rec}
 u_j=1-s_j,\qquad
 P(z)=\exp\left(\sum_{j\ge1}\frac{u_j}jz^j\right)=\sum_{j\ge0}p_j z^j,
 \qquad k p_k=\sum_{j=0}^{k-1}u_{k-j}p_j .
\end{equation}
Here \(p_0=1\) and the last equality, for \(k\ge1\), follows
by logarithmic differentiation. The first \(m\) controls determine
the coefficients through degree \(m\), and conversely. Unspecified
higher controls may be chosen freely.

\begin{lemma}[Coefficient criterion]\label{prelim:control}
For \(1\le n\le m\), one has \(W(n,m)\le c\) if and only if
there are controls \(|s_j|\le c\) for \(1\le j\le m\) such that
\(p_n=p_{n+1}=\cdots=p_m=0\).
\end{lemma}
\begin{proof}
Divide a minimizing tuple by any one of its unit entries, and call
the resulting tuple \(y\). Its powers \(s_j=S_j(y)\) are unchanged
in modulus. Using all these powers in \eqref{prelim:rec} gives
\[
              P(z)=\frac{\prod_{\ell=1}^n(1-y_\ell z)}{1-z},
\]
a polynomial of degree at most \(n-1\). Conversely, factor
\(B(z)=\sum_{j<n}p_jz^j\) as \(\prod_{\ell=2}^n(1-y_\ell z)\),
padding by zero parameters if necessary, and put \(y_1=1\).
The two series \(B\) and \(P\) agree through degree \(m\), so the
first \(m\) power sums of \(y\) are exactly the given controls.
The maximum modulus of its entries is at least one. Dividing the
tuple by that maximum preserves the required inequalities.
\end{proof}

We will use this standard Newton--Girard correspondence in both
directions, as in \cite{Biro94,BiroUpper,Harcos}. In particular,
for \emph{any} polynomial \(B(0)=1\) of degree less than \(n\),
bounds on the inferred powers \(1-k[z^k]\log B\) through \(m\)
give the same bounds for some admissible tuple.

\subsection{A correction confined to the second half}
The diagonal has only one coefficient constraint. Changing the
controls by \(s_i\mapsto s_i+\Delta_i\) at \(n/2<i\le n\) multiplies
the series by \(\exp(-\sum \Delta_i z^i/i)\), whose quadratic and
higher terms begin after degree \(n\). Thus the change in \(p_n\) is
\begin{equation}\label{prelim:tail}
                   -\sum_{0\le j<n/2}\frac{p_j\Delta_{n-j}}{n-j}.
\end{equation}
If \(|\Delta_i|\le e\), the range of this change is the closed disk
of radius \(e\sum_{j<n/2}|p_j|/(n-j)\). Choose the phases to align
the nonzero summands, then scale all the increments by a common
factor of modulus at most one. This is the linear freedom used in
the Biró--Harcos construction. Prescribing a first half and solving
for a bounded second half is also central in \cite[Lemma~2.2]{Bakeas}.

\subsection{The exact outer regimes}
If \(m<n\), using all \(n\)-th roots of unity gives \(W(n,m)=0\).
Conversely, \(s_j=0\) through \(n\) would give \(p_n=1\). Thus
\(W(n,m)=0\) exactly for \(m<n\).

If \(m\ge2n-1\), then \(W(n,m)=1\) by the following version of
Cassels's argument~\cite{Cassels}. Suppose the maximum were less
than one. Rotate a unit node to one, use all powers and write
\(\bar P\) for coefficientwise conjugation. Then \(P\bar P\) has
degree at most \(2n-2\), whereas
\[
     P(z)\bar P(z)=
       \exp\left(\sum_{j\ge1}2(1-\Re s_j)\frac{z^j}j\right)
\]
has strictly positive coefficient at \(2n-1\), a contradiction.
The reverse strict inequality below \(2n-1\) will also follow
quantitatively from Theorem~\ref{linear:main}.

\section{A uniform Fourier estimate}\label{fourier:section}

We first study the diagonal, with no assumption on how rapidly the
controls vary. Truncate the \emph{exponent} at \(n\), so \(u_j=0\)
for \(j>n\). Use \(P_n\) for this entire function and write
\[
 Z_n=P_n(1)=\exp\sum_{j=1}^n\frac{u_j}j,\qquad
 a_j=\frac{[z^j]P_n}{Z_n},\qquad
 A_k=\sum_{j=0}^{k-1}|[z^j]P_n| .
\]
Thus \(a_j=p_j/Z_n\) for \(j\le n\), independent of what the
original continuation was. Even when \(p_n=0\), the truncation of
the exponent usually produces coefficients beyond \(n\). The
normalizing value \(Z_n\) never vanishes.

For \(x\in[-\pi n,\pi n]\), define
\begin{align*}
 \ell_n(x)&=\sum_{j=1}^n\frac{u_j}j(\e^{\ii jx/n}-1),
 &F_n(x)&=\exp\ell_n(x),\\
 D_n(x)&=\frac1n\sum_{j=1}^n u_j\e^{\ii jx/n},
 &G_n(x)&=F_n(x)D_n(x).
\end{align*}
These are periodic with period \(2\pi n\). In particular \(F_n\)
and \(G_n=F'_n/\ii\) have Fourier coefficients \(a_j\) and
\(j a_j/n\), respectively, at frequencies \(j/n\).

\begin{lemma}\label{fourier:decay}
For \(|s_j|\le .7\) and \(|x|\le\pi n\),
\[
              |F_n(x)|\le 32\min(1,|x|^{-1/15}),
\]
where the minimum is one at zero. A second estimate, useful later,
holds when \(|s_j|\le1\) and \(u_j=0\) for \(j\le D\),
\(0\le D\le n\). In that case
\[
           |F_n(x)|\le \e^2\exp\left(\frac13
                               \sum_{D<j\le n}\frac1j\right).
\]
\end{lemma}

\begin{proof}
For \(|v|=1\) and \(d=|v-1|\) we have
\begin{equation}\label{fourier:chord}
      d\le \tfrac43-\tfrac79\Re v-\tfrac19\Re(v^2).
\end{equation}
The difference of the right and left sides is
\((2-d)(d+4)(d-1)^2/18\). The second harmonic matters here.
The absolute size estimate \(d\le2\) would not give decay at
the required radii.

Put \(z=\e^{\ii x/n}\) and let \(a\) be the largest integer
in \([0,n]\) with \(a|z-1|\le1\). Write
\(H_{a,n}=\sum_{a<j\le n}1/j\).
For any \(l\ge a\), \(l<n\), summation by parts and the geometric
sum give
\[
        \left|\sum_{l<j\le n}\frac{z^j}j\right|
               \le\frac{2}{(l+1)|z-1|}\le2.
\]
For \emph{every} \(0\le l\le n\) the real part of this sum is
at least \(-2\). In fact, the terms up to \(a\) have nonnegative
real part by \(|z^j-1|\le j|z-1|\). This last conclusion applies
also to \(z^2\), with its own cutoff, including \(z^2=1\).

If \(|s_j|\le c\), then
\[
 \Re\bigl(u_j(z^j-1)\bigr)
 \le\Re z^j-1+c|z^j-1|
 \le \tfrac{4c}3-1+(1-\tfrac{7c}9)\Re z^j-\tfrac c9\Re z^{2j}.
\]
For \(j\le a\), use the first inequality and
\(|z^j-1|\le j|z-1|\) to bound the total contribution to
\(\Re\ell_n\) by \(c\). On \(a<j\le n\) use the second inequality.
At \(c=.7\) this yields
\[
   \Re\ell_n(x)\le .7-H_{a,n}/15+2(41/90+7/90)
                      \le 2-H_{a,n}/15 .
\]
Moreover
\(
 |x|\le2n|z-1|\le6(n+1)/(a+1)\le6\e^{H_{a,n}}
\)
by the sine bound on a half-period, \((a+1)|z-1|\le3\),
and harmonic comparison. This proves the first estimate. At
\(c=1\) with the prescribed initial zeros, start the tail at
\(\max(a,D)\). The same argument gives
\(\Re\ell_n\le1+2(2/9+1/9)+H_{D,n}/3\).
\end{proof}

\subsection{From energy to mass}
For \(0\le T\le\pi n\), put
\[
    B_n(T,r)=\frac1{2\pi}\int_{-T}^T G_n(x)\e^{-\ii rx}\,\dd x .
\]
If \(|s_j|\le1\), orthogonality gives
\((2\pi)^{-1}\int_{-\pi n}^{\pi n}|D_n|^2
 =n^{-1}\sum_{j=1}^n|u_j|^2\le4\).
Thus Bessel's inequality on the period, with this scaling, gives
\begin{equation}\label{fourier:energy}
 \frac1n\sum_{j=0}^{n-1}|j a_j-B_n(T,j/n)|^2
    \le 4\sup_{T\le|x|\le\pi n}|F_n(x)|^2.
\end{equation}
Indeed \(j a_j-B_n(T,j/n)\) is \(n\) times the corresponding
Fourier coefficient of \(G_n\) restricted to the complement of
\([-T,T]\). The same estimate holds for any finite set of indices.

\begin{lemma}\label{fourier:mass}
Let \(n\ge1\), \(|s_i|\le .7\), and \(h=\lceil n/2\rceil\).
Then
\begin{align}
 A_n&\le2048|Z_n|,&
 j|a_j|&\le4096\quad(1\le j\le n),&
 |Z_n|&\le128 A_h.\label{fourier:two}
\end{align}
If \(q\ge1\) is an integer, \(q^4\le n\) and \(0\le k\le
\min(n,3n/q^4)\), then
\begin{equation}\label{fourier:short}
                  \sum_{j<k}|a_j|\le8192/q .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{fourier:energy} at \(T=0\) and Cauchy--Schwarz,
\(\sum_{j<n}j|a_j|\le64n\), so
\(\sum_{h\le j<n}|a_j|\le128\).
For \(1\le k\le n\),
\[
  |Z_k/Z_n|\le \exp(-.3 H_{k,n})
                   \le ((k+1)/(n+1))^{.3}.
\]
When \(n\ge2\) and \(k=h\), this is at most
\((3/4)^{.3}\le15/16\). Apply induction to the same initial
controls at length \(h<n\), giving
\(A_n/|Z_n|\le 2048\cdot15/16+128=2048\).
The initial case is immediate from \(p_0=1\) and \(|Z_1|\ge1\).
The recurrence gives \(j|p_j|\le2A_j\), proving the pointwise
estimate. The same change of normalization for \(k\ge1\) in
\eqref{fourier:short} costs at most
\((4/q^4)^{.3}\le 4/q\).

For the reverse bound, let \(b_j=[z^j]P_n\) at all orders.
The coefficients are absolutely summable and
\[
       j|b_j|\le 2\sum_{1\le i\le\min(j,n)}|b_{j-i}|.
\]
In particular \(A_{j+1}\le(1+2/j)A_j\) for \(j\ge1\), so that
\(A_l\le(l/k)^2 A_k\) for \(1\le k\le l\). Summing the displayed
inequality for \(j\ge4n\) shows that the tail there has at most
half the total mass. Consequently
\(
 |Z_n|\le2 A_{4n}\le2(4n/h)^2 A_h\le128 A_h.
\)
\end{proof}

By \eqref{prelim:tail} and the last estimate in
\eqref{fourier:two}, an error \(|n a_n|\le e\) can be corrected
to \(p_n=0\) by changes of modulus at most \(128 e\) confined to
\(n/2<i\le n\). This observation will turn an approximate comparison
into an exact configuration.

\section{Comparison across arbitrary dimensions}\label{transfer:section}

Let \(I_{n,i}=[i/n,(i+1)/n)\), \(0\le i<n\). A source array of
controls \(s_1,\ldots,s_n\) gives target controls \(t_1,\ldots,t_m\)
by the rule
\begin{equation}\label{transfer:link}
 w_{ij}=|I_{n,i}\cap I_{m,j}|,\qquad
 \frac{t_{m-j}}m=\sum_{i<n} w_{ij}s_{n-i}.
\end{equation}
The reversal places each control opposite its coefficient in the
last recurrence. Equivalently \(t\) consists of the ordinary cell
averages of the piecewise constant function with successive values
\(s_1,\ldots,s_n\), using the partition into \(m\) equal intervals.
The row and column sums of \(w\) are \(1/n\) and \(1/m\), respectively.
In particular \(\max |t_j|\le\max |s_i|\).
In this section \(a_i=a_i(s)\) and \(a'_j=a_j(t)\) are normalized
at their respective lengths, as in Section~\ref{fourier:section}.

\begin{lemma}[Mesh comparison]\label{transfer:mesh}
Suppose \(q\ge1\) is an integer, \(n,m\ge q^{230}\),
\(|s_i|\le .7\) and \eqref{transfer:link} holds. Then
\begin{align}
 \mathcal C&:=\sum_{i<n,\, j<m}w_{ij}|n a_i-m a'_j|
                       \le 22\,656/q,\label{transfer:cost}\\
 |n a_n-m a'_m|&\le 2\mathcal C .\label{transfer:terminal}
\end{align}
The estimate \eqref{transfer:cost} holds also if \(m=n\)
and \(t\) is obtained by changing just the first control to any
value of modulus at most \(.7\).
\end{lemma}

\begin{proof}
For \eqref{transfer:link}, subtract the two last recurrences,
using both marginals of \(w\). The exact difference is
\[
      n a_n-m a'_m
        =\sum_{i,j}w_{ij}(1-s_{n-i})(n a_i-m a'_j),
\]
which implies \eqref{transfer:terminal}. It remains to prove
\eqref{transfer:cost} without making a comparison of individual
controls.

Write \(h=1/n+1/m\), \(r=i/n\), \(v=j/m\). Whenever \(w_{ij}>0\)
we have \(|r-v|\le h\). For \(T=q^{75}\), \(|x|\le T\), the kernels
\[
 e_x(y)=\e^{\ii xy},\qquad
 k_x(y)=\frac{\e^{\ii xy}-1}{y}
       =\ii x\int_0^1\e^{\ii xyt}\,\dd t
\]
on \(0\le y\le1\) have Lipschitz constants at most \(T\) and
\(T^2/2\), respectively, taking \(k_x(0)=\ii x\). The functions
\(D_n,\ell_n\) are averages of \(1-s_{n-i}\) times these kernels
at \(1-r\). For either kernel \(f\), the source minus target
difference is
\[
       \sum_{i,j} w_{ij}(1-s_{n-i})\big(f(1-r)-f(1-v)\big).
\]
It follows that \(|D_n-D_m|\le2hT\) and
\(|\ell_n-\ell_m|\le hT^2\), with functions at length \(m\)
computed from \(t\). The same two bounds hold for the change of
the first control alone, since then the changes have modulus at
most \(2/n\) and \(2T/n\), respectively.

By Lemma~\ref{fourier:decay}, the exponential along the straight
segment joining the two logarithms has modulus at most \(32\).
Consequently \(|F_n-F_m|\le32 hT^2\). Using
\(|D_n|,|D_m|\le2\) and \(|e_x(r)-e_x(v)|\le hT\), we get
\[
 |G_n(x)\e^{-\ii rx}-G_m(x)\e^{-\ii vx}|
                       \le192 hT^2 .
\]
Integration over \([-T,T]\), contained in both periods, yields
\begin{equation}\label{transfer:low}
 |B_n(T,r)-B_m(T,v)|\le1024hT^3\le2048/q^5.
\end{equation}
On the other hand, \eqref{fourier:energy} and
Lemma~\ref{fourier:decay} give
\[
 \frac1n\sum_{i<n}|i a_i-B_n(T,i/n)|
     \le\left(\frac1n\sum_{i<n}|i a_i-B_n(T,i/n)|^2\right)^{1/2}
     \le64/q^5,
\]
and likewise on the target. If \(X_i=n a_i\), \(Y_j=m a'_j\),
we have thus bounded
\(\sum w_{ij}|rX_i-vY_j|\) by \((128+2048)/q^5\).

To divide by the mesh coordinate without losing control at zero,
let \(b=q^4\). For arbitrary complex \(X,Y\),
\[
 |X-Y|\le \ind_{\{br<1\}}|X|+\ind_{\{bv<1\}}|Y|
            +b\bigl(|rX-vY|+h|Y|\bigr) .
\]
Indeed multiply \(X-Y\) by \(\max(1,br)\), add and subtract
\(\max(1,bv)Y\), and use the Lipschitz property of the maximum.
The two initial segments in the sum have lengths in cells at most
\(n/b+1\), \(m/b+1\). Apply \eqref{fourier:short} to each and
\eqref{fourier:two} to the remaining error. This gives
\[
 \mathcal C\le\frac{2\cdot8192}{q}
      +q^4\left(\frac{128+2048}{q^5}+2048h\right)
      \le\frac{22\,656}{q}.
\]
Only the low-frequency comparison used the choice of controls,
so the first-entry assertion follows as well.
\end{proof}

\begin{theorem}[Diagonal transfer]\label{transfer:main}
For \(q\ge1\) integral and \(n,m\ge q^{230}\), we have
\[
                   R_m\le R_n+5\,799\,936/q.
\]
In particular \(R_n\) has a limit \(\rho\le .6937\), and
\eqref{main:mod} holds.
\end{theorem}

\begin{proof}
First suppose a control array with \(p_n=0\) is bounded by
\(c\le .7\). Lemma~\ref{transfer:mesh} yields target controls
bounded by \(c\) with \(|m a'_m|\le45\,312/q\).
The correction after Lemma~\ref{fourier:mass} and
Lemma~\ref{prelim:control} give
\[
              R_m\le c+128\cdot45\,312/q .
\]
This proves the assertion if \(R_n\le.7\), using a minimizer.
If \(R_n>.7\), take instead a sufficiently large even source
dimension \(2K\ge q^{230}\) with \(K\ge10^{20}\).
Theorem~\ref{start:main} gives \(R_{2K}\le.6937<R_n\).
Either way the same bound follows.

Interchange \(m,n\) to obtain the Cauchy criterion. Letting
\(m\to\infty\) gives \eqref{main:mod}, and the even subsequence
gives the stated upper bound for \(\rho\).
\end{proof}

\section{An exact variational problem}\label{continuum:section}

The comparison argument also gives an intrinsic limit problem.
It records arbitrary weak limits of rapidly varying power sums.
For \(0\le c\le .7\) write \(\mathcal U_c\) for the set of complex
functions on \([0,1]\) satisfying
\[
 U(0)=0,\qquad
       |(y-x)-(U(y)-U(x))|\le c(y-x)
           \qquad(0\le x\le y\le1).
\]
This is a compact set in the uniform norm, by Arzelà--Ascoli.
Each member is of the form \(U(x)=\int_0^x(1-s(t))\,\dd t\) with
\(\|s\|_\infty\le c\). Conversely every such measurable control
gives a member. The slope prescription at resolution \(n\) is
\[
 s^{(n)}_j=1-n\big(U(j/n)-U((j-1)/n)\big)
       \qquad (1\le j\le n).
\]
For an arbitrary control array \(v\) of length \(n\) put
\(\tau_n(v)=n p_n(v)/Z_n(v)\). Define \(T_n(U)=\tau_n(s^{(n)})\).

\begin{theorem}\label{continuum:main}
The functions \(T_n\) converge uniformly on \(\mathcal U_{.7}\)
to a continuous complex function \(T\), with
\[
          |T_n(U)-T(U)|\le45\,312/q
                   \qquad (n\ge q^{230},\ q\in\N,\ q\ge1).
\]
For \(0\le c\le .7\) we have
\begin{equation}\label{continuum:zero}
 \rho\le c \quad\Longleftrightarrow\quad
             \exists\,U\in\mathcal U_c\ \text{with}\ T(U)=0.
\end{equation}
In fact \(\rho\le c+128|T(U)|\) for every \(U\in\mathcal U_c\).
\end{theorem}

\begin{proof}
If \(n\) is a multiple of \(m\), averaging the \(n\) controls on
the \(m\)-mesh gives exactly the \(m\) controls of the same
primitive. Hence \eqref{transfer:terminal} bounds
\(|T_n(U)-T_m(U)|\) by \(45\,312/q\) if both lengths are at
least \(q^{230}\). Comparing two arbitrary lengths with a common
multiple gives uniform Cauchy convergence. Keeping the shorter
length fixed and sending multiples to infinity gives the stated
constant. Each \(T_n\) is continuous in finitely many values of
\(U\). In particular convergence of the primitives even just
pointwise in this class implies convergence of the functional.

We record also the consequence for varying arrays. If \(n\to\infty\),
\(|v_j^{(n)}|\le.7\) and the polygonal primitives of \(1-v^{(n)}\)
converge pointwise to \(U\), then
\begin{equation}\label{continuum:weak}
                       \tau_n(v^{(n)})\longrightarrow T(U).
\end{equation}
Indeed the slope prescription for each polygonal primitive
recovers its own array at its own resolution. The uniform comparison
with \(T\) and continuity prove the assertion. The same argument
works along any subsequence.

Now take minimizing zeros \(p_n=0\) along dimensions tending
to infinity. Their controls are eventually in the disk of radius
\(.7\), by Theorem~\ref{transfer:main}. Extract a uniformly
convergent subsequence of the corresponding primitives. The
limit \(U\) is in \(\mathcal U_\rho\) by the increment inequality,
and \(T(U)=0\) by \eqref{continuum:weak}. Conversely the final
correction of Section~\ref{fourier:section} shows
\(R_n\le c+128|T_n(U)|\) for every \(U\in\mathcal U_c\).
Taking limits proves both claims.
\end{proof}

Equivalently, \(\rho\) is the minimum of \(\Lip(\id-U)\) on the
zero set of \(T\) in \(\mathcal U_{.7}\). The variable \(U\)
contains the entire history of the controls, with no differentiability
or phase restriction on \(s\).

\section{Sublinear increases in the number of powers}\label{overrun:section}

\begin{theorem}\label{overrun:main}
Let \(q,N,k\) be integers with \(q\ge 10^9\), \(k\ge0\) and
\(N\ge q^{1382}(k+1)\). Then
\[
                 |W(N,N+k)-\rho|\le \frac{10^8}{q}.
\]
In particular, for every sequence of nonnegative integers \(k_N=o(N)\),
\[
                   \lim_{N\to\infty} W(N,N+k_N)=\rho .
\]
\end{theorem}

The diagonal construction prescribes the powers through the number of
nodes. Beyond that point the polynomial determines all further powers.
We arrange that these new powers vary slowly by making the prescribed
controls constant on long blocks. The first block will have value
\(1/2\). This makes the coefficients needed to recover the new powers
those of \((1-z)^{-1/2}\), whose convolution square is particularly
simple.

\subsection{Replication with an exact terminal zero}

For an array \(s\) of length \(n\), write \(p_j(s)\) for its coefficients
through degree \(n\), and use the normalization
\[
 Z(s)=\exp\left(\sum_{j=1}^n\frac{1-s_j}{j}\right),
 \qquad a_j(s)=\frac{p_j(s)}{Z(s)}.
\]
The length in \(Z\) is always that of its argument.

We recall the half bound of Bir\'o~\cite{BiroLower}, in the form
\(R_n>1/2\) for every \(n\ge1\). Here is a short verification.
If \(|s_i|\le1/2\) through \(n\), put \(B_j=\sum_{i<j}p_i(s)\),
\(A_j=\sum_{i<j}|p_i(s)|\) and \(D_j=2|B_j|^2-A_j^2\), with sums
starting at zero. For \(1\le j\le n\), the recurrence gives
\(|jp_j(s)-B_j|\le A_j/2\). Writing \(p_j=p_j(s)\), expansion gives
\[
 D_{j+1}-\left(1+\frac1j\right)D_j
 =|p_j|^2+\frac2j\left\{\left(j|p_j|-\frac{A_j}2\right)^2
       +\frac{A_j^2}4-|jp_j-B_j|^2\right\}\ge0.
\]
Thus \(D_n\ge nD_1=n\). If \(p_n=0\), then \(|B_n|\le A_n/2\),
a contradiction. Attainment and the control criterion
in Section~\ref{sec:prelim} give the claimed bound.

\begin{lemma}\label{overrun:blocks}
Suppose \(q\ge 10^9\), \(n\ge q^{230}\) is even, and \(R_n\le0.7\).
For each integer \(\ell\ge1\), set \(m=n\ell\). There are controls
\(v_1,\ldots,v_m\), constant on each block
\((b-1)\ell<j\le b\ell\), \(1\le b\le n\), with
\[
 v_1=\tfrac12,\qquad p_m(v)=0,\qquad
 \max_{1\le j\le m}|v_j|\le R_n+\frac{40\,000\,000}{q}.
\]
\end{lemma}

\begin{proof}
Take controls \(u\) of length \(n\) attaining \(R_n\), with \(p_n(u)=0\).
Replace \(u_1\) by \(1/2\) and call the resulting array \(s\).
The half bound gives \(|s_j|\le R_n\). By the first-entry estimate
in Lemma~\ref{transfer:mesh},
\[
                  \sum_{i<n}|a_i(u)-a_i(s)|\le\frac{22\,656}{q}.
\]
For \(1\le j\le n\), the recurrence and Lemma~\ref{fourier:mass} give
\(j|a_j(u)|\le 2\sum_{i<n}|a_i(u)|\le4096\). In particular
\(|a_{n-1}(u)|\le8192/q\) since \(2(n-1)\ge q\).
Comparing the terminal recurrences, only the term at \(i=n-1\)
sees a change in the multiplier \(1-u_{n-i}\). Hence
\begin{align*}
 |n a_n(s)|
 &\le 2|a_{n-1}(u)|+2\sum_{i<n}|a_i(u)-a_i(s)|\\
 &\le \frac{100\,000}{q}.
\end{align*}

Repeat each entry of \(s\) exactly \(\ell\) times to obtain \(t\).
In reverse order this reads \(t_{m-j}=s_{n-\lfloor j/\ell\rfloor}\)
for \(0\le j<m\). Put
\[
 x_i=n a_i(s),\qquad y_j=m a_j(t),\qquad
 \mathcal C=\frac1m\sum_{j<m}|x_{\lfloor j/\ell\rfloor}-y_j|.
\]
Each fine cell is contained in one coarse cell, so
Lemma~\ref{transfer:mesh} gives \(\mathcal C\le22\,656/q\).
In the recurrence for \(n a_n(s)\), replicate each summand \(\ell\)
times with weight \(1/\ell\). Subtraction now gives
\[
 n a_n(s)-m a_m(t)=
 \frac1m\sum_{j<m}(1-t_{m-j})(x_{\lfloor j/\ell\rfloor}-y_j).
\]
It follows that \(|m a_m(t)|\le 100\,000/q+2\mathcal C\le150\,000/q\).

To correct this residual, we need a direction constant on each block.
Define \(\theta(z)=|z|/z\) for \(z\ne0\), \(\theta(0)=0\), and set
\[
 \phi_j=\theta(x_{\lfloor j/\ell\rfloor}),\qquad
 D=\sum_{0\le j<m/2}\frac{\phi_j y_j}{m-j}.
\]
Since \(\Re(\theta(x)y)\ge |x|-|x-y|\) and \(1\le m/(m-j)\le2\)
on this range, we obtain
\begin{align*}
 \Re D
 &\ge \frac1m\sum_{j<m/2}|x_{\lfloor j/\ell\rfloor}|-2\mathcal C\\
 &=\sum_{i<n/2}|a_i(s)|-2\mathcal C
 \ge\frac1{128}-\frac{45\,312}{q}\ge\frac1{256}.
\end{align*}
The equality uses the evenness of \(n\), and the next inequality uses
Lemma~\ref{fourier:mass} on the coarse grid.

With \(\lambda=m a_m(t)/D\), change \(t_{m-j}\) to
\(v_{m-j}=t_{m-j}+\lambda\phi_j\) for \(0\le j<m/2\), leaving
the other entries unchanged. The midpoint is a block boundary,
so the change preserves the block structure and the first block.
The exact variation formula in Section~\ref{sec:prelim} gives
\[
 \frac{m p_m(v)}{Z(t)}
   =m a_m(t)-\lambda D=0.
\]
Here the normalization stays fixed at its value before the change.
Finally, \(|\lambda|\le 256\cdot150\,000/q\le 40\,000\,000/q\).
\end{proof}

\subsection{Continuing the powers past the last block}

\begin{lemma}\label{overrun:continuation}
Let \(n\ge2\), \(\ell\ge1\), \(m=n\ell\). Suppose that the controls
\(v_1,\ldots,v_m\) are constant on blocks of length \(\ell\), take
the value \(1/2\) on the first block, and satisfy
\(p_m(v)=0\) and \(|v_j|\le c\le1\). For each integer \(0\le h\le\ell\),
\[
             W(m,m+h)\le c+16n^2\sqrt{h/\ell}.
\]
\end{lemma}

\begin{proof}
Abbreviate \(p_j=p_j(v)\) for \(0\le j\le m\).
The controls on the first block determine
\[
 p_j=b_j\quad(0\le j\le\ell),\qquad
 b_j=[z^j](1-z)^{-1/2}=\frac1{4^j}\binom{2j}{j}.
\]
We need the identities and estimate
\begin{equation}\label{overrun:kernel}
 \sum_{j=0}^r b_j b_{r-j}=1,\qquad
 \sum_{j<r} b_j=2r b_r\le2\sqrt r\qquad(r\ge0).
\end{equation}
The first identity follows by squaring the generating function.
The relation \(2(j+1)b_{j+1}=(2j+1)b_j\) telescopes to the second
identity. It also gives \((j+1)b_j^2\le1\) by induction, since
\((j+2)(2j+1)^2\le4(j+1)^3\). This proves the estimate.

Let \(A_j=\sum_{i<j}|p_i|\). For \(1\le j\le m\), the recurrence
gives \(j|p_j|\le2A_j\), so
\[
 A_{j+1}\le (1+2/j)A_j\le ((j+1)/j)^2 A_j.
\]
Starting at \(A_\ell\le2\sqrt\ell\), we obtain for \(\ell\le j\le m\)
\begin{equation}\label{overrun:point}
 A_j\le (j/\ell)^2\,2\sqrt\ell,\qquad
 |p_j|\le\frac{4j}{\ell^{3/2}}\le\frac{4n}{\sqrt\ell}.
\end{equation}

Extend the last control constantly for the moment, and measure the
error in the continued recurrence by
\[
 E_r=\sum_{j<m}\bigl(1-v_{\min\{m,m+r-j\}}\bigr)p_j
 \qquad (r\ge0).
\]
We have \(E_0=mp_m=0\). A term of \(E_{r+1}-E_r\) can be nonzero
only when \(m+r-j=b\ell\) for some \(1\le b<n\). Each boundary
gives at most one index \(j\), and \(j=(n-b)\ell+r\ge\ell\).
Every jump has modulus at most \(2\), so \eqref{overrun:point} yields
\begin{equation}\label{overrun:step}
            |E_{r+1}-E_r|\le\frac{8n^2}{\sqrt\ell}.
\end{equation}

To recover the actual continuation, factor
\(Q(z)=\sum_{j<m}p_jz^j\) as in Section~\ref{sec:prelim}.
Adjoin the node \(1\) and pad with zeros to obtain \(m\) nodes.
Write \(u_i\) for their power sums before normalization. Factoring
\(Q\) and accounting for the node \(1\) gives the formal identity
\[
          \exp\left(\sum_{i\ge1}(1-u_i)\frac{z^i}{i}\right)=Q(z).
\]
Since \(p_m(v)=0\), the series for \(v\) agrees with \(Q\) through
degree \(m\). Taking formal logarithms gives \(u_i=v_i\) for
\(1\le i\le m\). The recurrence for \(Q\) at degree \(m+r\) reads
\[
                    \sum_{j<m}(1-u_{m+r-j})p_j=0.
\]
Set \(e_r=u_{m+r}-v_m\), so \(e_0=0\). Subtracting this identity
from the definition of \(E_r\) leaves only terms with \(j<r\).
For \(0\le r\le\ell\) we may thus write
\[
                    E_r=\sum_{j=0}^r b_j e_{r-j}.
\]
Convolving once more by \(b\) gives
\(\sum_{j=0}^r b_j E_{r-j}=\sum_{i=0}^r e_i\) by
\eqref{overrun:kernel}. Subtract consecutive identities and use
\(E_0=0\). For \(1\le r\le\ell\) this gives
\[
 e_r=\sum_{i=0}^{r-1} b_{r-1-i}(E_{i+1}-E_i),\qquad
 |e_r|\le 16n^2\sqrt{r/\ell}
\]
by \eqref{overrun:kernel} and \eqref{overrun:step}.
Since \(|v_m|\le c\), all power sums through \(m+h\) satisfy the
asserted bound. The maximum modulus of the nodes is at least one.
Dividing every node by this maximum can only decrease the magnitudes
of the power sums.
\end{proof}

\subsection{Choosing the block length}

\begin{proof}[Proof of Theorem~\ref{overrun:main}]
Choose
\[
 n=2q^{230},\qquad \ell=\lfloor N/n\rfloor,\qquad
 m=n\ell,\qquad h=N+k-m.
\]
The hypothesis gives \(N\ge n\), hence \(\ell\ge1\),
\(N<2n\ell\) and \(h\le n(k+1)\). In particular
\[
 n^4q^2h\le n^5q^2(k+1)
      =\frac{64}{n}q^{1382}(k+1)
      \le \frac{64N}{n}\le 128\ell.
\]
Thus \(h\le\ell\) and \(16n^2\sqrt{h/\ell}\le512/q\).

The diagonal estimate and the bound on \(\rho\) give
\[
 R_n\le\rho+\frac{5\,799\,936}{q}
     \le0.6937+\frac{5\,799\,936}{10^9}<0.7.
\]
We can apply Lemma~\ref{overrun:blocks}. The resulting bound
\(c=R_n+40\,000\,000/q\) is at most one, as required by
Lemma~\ref{overrun:continuation}. Since \(m+h=N+k\), padding the
\(m\) nodes by \(N-m\) zeros now gives
\[
 R_N\le W(N,N+k)\le W(m,m+h)
     \le R_n+\frac{40\,000\,000+512}{q}.
\]
The lower bound uses the first \(N\) powers alone. Applying the
diagonal estimate at both \(N\) and \(n\) proves the quantitative
claim, since \(5\,799\,936+40\,000\,000+512<10^8\).

Finally, if \(k_N=o(N)\), then for each fixed integer \(q\ge10^9\)
the hypothesis \(q^{1382}(k_N+1)\le N\) holds eventually. Hence
\(\limsup_{N\to\infty}|W(N,N+k_N)-\rho|\le10^8/q\).
Letting \(q\) tend to infinity proves the limit.
\end{proof}

\section{Transfer at an interior ratio}\label{comm:section}

Fix \(0<b<1\). We use \(M\) for a source window length, so that
the degree constraint is \(<n\) with \(n/M\to b\). The powers
need only be bounded by one. In this range the Fourier decay
of Lemma~\ref{fourier:decay} is no longer available. We instead
compare the effect of a smooth cutoff on the logarithmic derivative.

\begin{theorem}[Transfer of a cluster value]\label{comm:cross}
Suppose that \(n/M\to b\), \(M\to\infty\) and there are feasible
tuples with all \(M\) powers bounded by \(c_M\le1\), where
\(c_M\to c\). Indices may run along any sequence. For every other
sequence \(1\le n'\le m'\), \(m'\to\infty\), \(n'/m'\to b\),
we have \(\limsup W(n',m')\le c\).
\end{theorem}

\subsection{A coefficientwise cutoff}

Set \(u_j=1-s_j\) through \(M\) using the rotated powers of the
tuple, and \(u_j=0\) thereafter. Take \(P\) from \eqref{prelim:rec}
with this choice. Thus \(p_k=0\) on \(n\le k\le M\).
Write \(t_j=j/M\). For a bounded test function \(\phi\) on
\([0,\infty)\) set
\[
  P^\phi(z)=\sum_{k\ge0}\phi(t_k)p_k z^k,\quad
  g^\phi=P^\phi/P,\quad g_k^\phi=[z^k]g^\phi,\quad
  G_k^\phi=M g_k^\phi\quad(k\ge1).
\]
These quantities will also be used for general arrays \(u\)
with \(|u_j|\le2\), vanishing for \(j>M\).
If \(\delta_x\phi(t)=\phi(t+x)-\phi(t)\), then
\begin{equation}\label{comm:identity}
       k g_k^\phi=\sum_{j=1}^k u_j g_{k-j}^{\delta_{t_j}\phi}
                     \qquad(k\ge1).
\end{equation}
Indeed \(z(P^\phi)'=\sum_{j\ge1}u_j z^j P^{\phi(\cdot+t_j)}\)
by \eqref{prelim:rec}. Apply the quotient rule using
\(zP'/P=\sum u_jz^j\). This is a formal identity, valid without
smoothness and at any choice of the scale \(M\).

A cutoff for \(b\) will mean a smooth function \(\chi\) equal to
one through some \(a>b\) and zero from some \(a'<1\) onwards.
There are two exact identities on the source grids.
For each fixed such \(\chi\), eventually
\begin{equation}\label{comm:two}
 G^\chi_k=0\quad(1\le k\le M),\qquad
 G^\chi_k=G^{\chi_0}_k\quad(k\ge1)
\end{equation}
where \(\chi_0\) is another fixed cutoff and the starting index can
depend on both. Indeed \(P^\chi\) agrees with \(P\) through order
\(M\). In fact \(P^\chi=P^{\chi_0}=\sum_{k<n}p_kz^k\).
The second identity will allow the width of the cutoff near \(b\)
to be chosen independently of a short extension beyond \(1\).

\subsection{A summable series of iterated differences}

Since \(g^\phi_0=\phi(0)\), iteration of \eqref{comm:identity}
gives \(G_k^\phi=\sum_{d\ge1}B^\phi_{d,k}\), where
\begin{equation}\label{comm:layers}
 \begin{aligned}
 B^\phi_{1,k}&=u_k\,\frac{\phi(t_k)-\phi(0)}{t_k},\\
 B^\phi_{d+1,k}&=\frac1k\sum_{j=1}^{k-1}u_j B^{\delta_{t_j}\phi}_{d,k-j}.
 \end{aligned}
\end{equation}
The terms vanish for \(d>k\). We separate
\(H_k^\phi=G_k^\phi-B^\phi_{1,k}\), since a rough dependence on
the single entry \(u_k\) occurs in the first term.

Suppose \(\phi\) has five bounded continuous derivatives, with
\(D_d=\|\phi^{(d)}\|_\infty\). The same estimates work when \(D_d\)
bounds a \(d\)-fold difference divided by the product of the steps.
For \(d\le5\), induction gives
\[
              |B^\phi_{d,k}|\le 2^d D_d\, t_k^{d-1}.
\]
Indeed in the induction step use
\(\|(\delta_{t_j}\phi)^{(d)}\|_\infty\le t_j D_{d+1}\),
\(t_j\le t_k\) and \(t_{k-j}\le t_k\). From the fifth step on
use \(\|(\delta_{t_j}\phi)^{(5)}\|_\infty\le2D_5\) instead, and
\(\sum_{i<k}i^4\le k^5/5\). This gives
\begin{equation}\label{comm:geometric}
       |B^\phi_{d,k}|\le 32 D_5\,t_k^4(4/5)^{d-5}
                   \qquad (d\ge5).
\end{equation}
The tail is uniformly summable for \(k\le2M\). Also for each fixed
\(d\), linearity in \(\phi\) and iteration with
\(\|(\delta_x\phi)'\|_\infty\le2D_1\) give the rough bound
\(2\cdot4^{d-1}D_1\). Replacing \(\phi\) by the difference of
two translates gives a Lipschitz bound in the translation parameter
with constant \(2\cdot4^{d-1}D_2\).

\subsection{Weak transfer and regularity on the new grids}

Identify an array \(u\) with the step function on \(0<t\le2\)
having value \(u_j\) on \(((j-1)/M,j/M]\). From the source
sequence extract a weakly converging subsequence in \(L^2(0,2)\).
Its limit \(v\) vanishes beyond one and satisfies
\(|1-v(t)|\le c\) almost everywhere on \((0,1)\), by convexity
and weak closedness of the disk constraint with bound \(c+\epsilon\)
for each \(\epsilon>0\).
For every positive integer \(D\) use a target array equal to the
cell averages of \(v\) on the grid of length \(D\), zero past \(D\).
It satisfies the disk constraint with bound \(c\) and converges
strongly in \(L^1\) to \(v\) as \(D\to\infty\). The latter follows
by approximating \(v\) by continuous functions.

\begin{lemma}\label{comm:regular}
For each fixed test function \(\phi\) as above, the source and
target arrays \(G^\phi\) have a common weak limit on \((0,2)\).
The same holds for \(H^\phi\). On the target grids there is a
continuous \(h^\phi\) on \([0,2]\) such that
\[
          \max_{1\le k\le2D}|H^\phi_k-h^\phi(k/D)|\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
We give the details because weak convergence alone would not
allow products of arbitrary oscillating arrays to be passed to
the limit. For either grid, using \(M\) temporarily for its size,
consider the primitives
\[
  P_{M,d}(x,\theta)=\frac1M
    \sum_{1\le i\le Mx} B^{\phi(\cdot+\theta)}_{d,i},
           \qquad 0\le x\le2,\quad \theta\ge0 .
\]
For each fixed \(d\) these converge to a common continuous function
\(P_d\), uniformly for \(x\in[0,2]\) and \(\theta\) in any fixed
compact interval. For \(d=1\), use weak convergence of \(u\)
and continuity, including at zero, of the divided difference.
Replacing a continuous multiplier by its values at the right
endpoints of the cells costs \(o(1)\). Pointwise convergence
upgrades to uniform convergence by the translation estimate and
the bound \(O_d(|x-x'|+M^{-1})\) for a change of endpoint.

For the induction step, multiply the terms of order \(d+1\)
by \(t_k\) before summing. The resulting primitive is
\[
 \frac1M\sum_{1\le j\le Mx} u_j
     \big(P_{M,d}(x-t_j,\theta+t_j)-P_{M,d}(x-t_j,\theta)\big).
\]
The induction hypothesis allows replacement by \(P_d\) with
uniformly small error. Weak convergence now gives the limit
\[
  \int_0^x v(t)
       \big(P_d(x-t,\theta+t)-P_d(x-t,\theta)\big)\,\dd t .
\]
The argument applies to both grids. Convergence of bounded
primitives here means convergence of integrals against interval
indicators, hence weak convergence of the uniformly bounded step
functions by approximation. On \([\epsilon,2]\) divide the weighted
step functions by the mesh times, whose reciprocals converge
uniformly to \(1/t\). The discarded part costs \(O_d(\epsilon)\)
for the unweighted primitives. This proves the induction, with
uniformity again by the endpoint and translation bounds. Summing
\eqref{comm:geometric} proves both weak assertions.

On a target grid write \(v_j^{(D)}\) for the averages, extended by
zero off the grid. For fixed \(d\ge1\) reindex the sum of order
\(d+1\) by \(i=k-j\), so the term at \(i\) contains
\(v^{(D)}_{k-i} B^{\delta_{(k-i)/D}\phi}_{d,i}\).
If \(k\ge\epsilon D\) and \(0\le l\le2D-k\), then
\begin{align*}
 |B^\phi_{d+1,k+l}-B^\phi_{d+1,k}|
 &\le C_{d,\phi,\epsilon}
    \left(\frac lD+
     \frac1D\sum_{j\in\mathbb Z}
          |v^{(D)}_{j+l}-v^{(D)}_j|\right).
\end{align*}
The first term accounts for the \(l\) extra summands, the change
of denominator and the translation of the test function. The
second uses boundedness of the preceding terms. This sum divided
by \(D\) tends to zero whenever \(D\to\infty\) and \(l/D\to0\),
by strong \(L^1\) convergence on the line with zero extension
and translation continuity. At zero the earlier rough first
derivative estimate applied to \(\delta_{t_j}\phi\) gives
\(|B^\phi_{d+1,k}|\le C_{d,\phi}k/D\).
Thus each fixed term of order at least two is asymptotically
equicontinuous in the mesh coordinate. The uniform tail bound
gives the same conclusion for \(H^\phi\). Piecewise linear
interpolation, with value zero at the origin, now gives
subsequential uniform compactness. Every subsequential limit
represents the same weak limit and is continuous, so all coincide.
\end{proof}

\subsection{Crossing the right endpoint}

\begin{proof}[Proof of Theorem~\ref{comm:cross}]
For any fixed cutoff \(\chi\), on \((0,1)\) the first identity in
\eqref{comm:two}, the explicit first term of \eqref{comm:layers}
and Lemma~\ref{comm:regular} give
\begin{equation}\label{comm:cancel}
                  h^\chi(t)=\frac{1-\chi(t)}{t}v(t)
                     \quad\text{almost everywhere}.
\end{equation}
On each target grid average this identity on each cell.
The multiplier of \(v\) extends continuously to zero and \(v\)
is bounded. Uniform continuity of this multiplier and of \(h^\chi\)
gives
\[
                \max_{1\le k\le D}|G^\chi_k|=o(1)
                 \quad(D\to\infty).
\]
Beyond one the linear term vanishes on both grids. The second
identity of \eqref{comm:two} now shows that all the functions
\(h^\chi\) agree with \(h^{\chi_0}\) almost everywhere on \((1,2)\)
for any fixed reference cutoff \(\chi_0\). By continuity this
agreement holds on \([1,2]\). Write \(h_*\) for the common function
there. Since \(\chi_0\) vanishes near one, \eqref{comm:cancel}
from the left and \(|1-v|\le c\) imply
\[
                         |1-h_*(1)|\le c .
\]

Choose \(0<\epsilon<1/16\). Take \(\delta>0\) so small that
\(2\delta\le\epsilon/8\), \(b(1+\delta)<1\) and
\[
            |1-t h_*(t)|\le c+\epsilon
                     \qquad (1\le t\le1+2\delta).
\]
Only now choose a fixed cutoff \(\chi\) with upper endpoint
\(a'<b(1+\delta)\). Take \(D=\lfloor m'/(1+\delta)\rfloor\).
On the \(D\)-grid use the previously defined averages \(u\) of
\(v\), and the associated \(P\). Eventually \(n'/D>a'\), so
\(B=P^\chi\) is a polynomial of degree \(<n'\) with \(B(0)=1\).
Also \(m'/D\le1+2\delta\) eventually. For \(D<k\le m'\) we have
\[
             G_k^\chi=H_k^\chi=h_*(k/D)+o(1)
\]
uniformly. Hence \(|G_k^\chi|\le4\) there for all large \(D\) and
\[
         \sum_{i=1}^{m'}|g_i^\chi|
                   \le o(1)+4(m'/D-1)\le\epsilon .
\]
The fixed-cutoff errors have been allowed to tend to zero after
the choice of \(\delta\). No uniformity in the derivatives of
narrowing cutoffs is required.

Finally, logarithmic differentiation of \(g^\chi\) gives
\[
 e_k=k[z^k]\log g^\chi
        =\frac kD G_k^\chi-\sum_{i=1}^{k-1}g_i^\chi e_{k-i}.
\]
The first term has modulus at most three for large \(D\), using
the estimate for \(t h_*(t)\) on the overrun. Thus \(|e_k|\le4\)
by induction and \(|e_k-(k/D)G_k^\chi|\le4\epsilon\).
The inferred powers from \(B\) are \(1-u_k-e_k\).
Through \(D\) they have modulus \(\le c+4\epsilon+o(1)\).
Thereafter \(u_k=0\) and they have modulus at most
\(c+5\epsilon+o(1)\). The polynomial criterion of
Section~\ref{sec:prelim} and then \(\epsilon\downarrow0\)
prove the theorem.
\end{proof}

\subsection{A single curve for all ratios}

At each \(0<b<1\), take a reference sequence \(m\to\infty\),
\(n=\max(1,\lfloor bm\rfloor)\). From any convergent subsequence
of its minima, Theorem~\ref{comm:cross} bounds the limsup of the
minima on every sequence with that ratio by the same cluster
value. Applying this to any two convergent subsequences in both
orders proves uniqueness of the limit \(L(b)\) for all such
sequences. Here \(0\le W\le1\) ensures subsequential compactness.

For \(b=0\) one eventually has \(m\ge2n-1\), giving \(L(0)=1\).
For \(b=1\), Theorem~\ref{overrun:main} gives \(L(1)=\rho\),
since \(m-n=o(n)\) and \(n\to\infty\). These are one-sided
statements with \(n\le m\).
To see continuity, if \(b_j\to b\), choose \(m_j\ge j\) and
\(1\le n_j\le m_j\) with \(|n_j/m_j-b_j|<1/j\) and
\(|W(n_j,m_j)-L(b_j)|<1/j\), possible by the just-proved limits.
The sequential assertion at \(b\) yields \(L(b_j)\to L(b)\).
A failure of \eqref{main:uniform} would give a sequence with
errors bounded away from zero. Extracting a convergent ratio
contradicts continuity and the sequential assertion. This also
proves uniqueness of the continuous function in \eqref{main:uniform}.
Comparison on a common \(m\)-grid using padding by zero nodes shows
that \(L\) is nonincreasing. The Cassels equality yields \(L=1\)
up to and including \(1/2\). The next sections determine where the
extreme values are attained.

\section{Strict departure from the diagonal}\label{rise:section}

Corollary~\ref{finite:longer} gives \(W(n,m)>R_n\) whenever
\(m>n\ge 2\). To distinguish the limiting values we need a gain
that stays positive as \(n\) grows with \(n/m\) bounded away from one.

\begin{theorem}\label{rise:main}
For all integers \(1\le n\le m\),
\begin{equation}\label{rise:finite}
 W(n,m)\ \ge\
 \min\left\{0.695,\ R_n+\frac{(1-n/m)^{12}}{10^{53}}\right\}.
\end{equation}
Consequently the limiting profile satisfies
\begin{equation}\label{rise:profile}
 L(b)\ \ge\ \rho+\frac{(1-b)^{12}}{10^{53}}
 \qquad (0\le b\le 1).
\end{equation}
Its minimum is attained only at \(b=1\).
\end{theorem}

For controls \(s_i\) write
\[
 f_j=|p_j|,\qquad A_k=\sum_{0\le j<k}f_j,\qquad
 P_k=\sum_{0\le j<k}p_j,\qquad A=A_n .
\]
Here \(A_k\ge 1\) for \(k\ge 1\), since \(p_0=1\).
When \(p_n=0\), the Euler recurrence gives
\begin{equation}\label{rise:row}
 P_n=\sum_{j=0}^{n-1}p_j s_{n-j}.
\end{equation}
If \(|s_i|\le c\) for \(1\le i\le n\), this gives \(|P_n|\le cA\).
We first show how a deficit in this inequality allows us to decrease
the bound on the controls while keeping \(p_n=0\). We then obtain
such a deficit from the extra vanishing coefficients. Each supplies
a shifted copy of \eqref{rise:row}. Comparing these copies forces
the phases of adjacent groups of coefficients to agree closely
if the deficit is small. We will show that this would make
\(|P_n|\) too large.

\subsection{A deformation preserving the terminal constraint to first order}

\begin{lemma}\label{rise:gain}
Let \(n\ge 1\), \(1/2\le c\le 0.695\) and \(\delta\ge 0\). Suppose that
\[
 |s_i|\le c\quad(1\le i\le n),\qquad p_n=0,\qquad
 |P_n|\le(c-\delta)A .
\]
Then \(R_n\le c-\delta^2/10^{27}\).
\end{lemma}

\begin{proof}
Necessarily \(\delta\le c\). For \(0\le j<n\), set
\[
 v_{n-j}=\frac{P_n}{A}\frac{\overline{p_j}}{f_j}\quad(f_j>0),
 \qquad v_{n-j}=0\quad(f_j=0).
\]
Thus \(|v_i|\le c-\delta\) and
\(\sum_{j<n}p_jv_{n-j}=P_n\). For \(w\in\C\) consider the controls
\begin{equation}\label{rise:motion}
 s_i(w)=s_i+w\frac{i}{n}(v_i-s_i)-w^2s_i
 \qquad (1\le i\le n).
\end{equation}
Denote the resulting coefficients and absolute masses by
\(p_j(w)\) and \(A_k(w)\). Define
\[
 Z_n(w)=\exp\left(\sum_{i=1}^n\frac{1-s_i(w)}{i}\right),
 \qquad F(w)=\frac{n p_n(w)}{Z_n(w)} .
\]
The coefficients through degree \(n\) are polynomials in the controls
and \(Z_n(w)\) never vanishes, so \(F\) is entire. Differentiating
the formal exponential with respect to \(s_i\) multiplies it by
\(-z^i/i\), where \(z\) is the series variable. The factor \(i/n\)
in \eqref{rise:motion} therefore gives
\[
 p_n'(0)=-\frac1n\sum_{i=1}^n p_{n-i}(v_i-s_i)=0
\]
by \eqref{rise:row}. Since \(p_n(0)=0\), both \(F(0)\) and \(F'(0)\)
vanish.

For \(|w|\le 10^{-3}\) we have
\[
 |s_i(w)|\le 0.695+2|w|+|w|^2<0.7 .
\]
Since \(|1-s_i(w)|\le2\), the Euler recurrence and
Lemma~\ref{fourier:mass} give
\[
 |F(w)|\le \frac{2A_n(w)}{|Z_n(w)|}\le 2\cdot2048=4096 .
\]
Apply the maximum modulus principle to \(F(w)/w^2\), filling in its
removable singularity at zero. On the same disk we obtain
\begin{equation}\label{rise:quadratic}
 |F(w)|\le 4096\cdot 10^6 |w|^2 .
\end{equation}

Now set \(x=\delta/10^{13}\) and \(r=c-x^2/2\). For \(1\le i\le n\)
the numbers \(1-xi/n-x^2\) and \(xi/n\) are nonnegative, since
\(0\le x\le 10^{-3}\). Hence
\begin{align*}
 |s_i(x)|
 &\le (1-xi/n-x^2)c+(xi/n)(c-\delta)\\
 &=c-cx^2-(i/n)x\delta
 \le r-(i/n)x\delta .
\end{align*}
Put \(\eta=4096\cdot 10^6 x^2\). On every index \(i>n/2\) we can
change \(s_i(x)\) by any complex number of modulus at most \(128\eta\)
without exceeding \(r\), because
\[
 128\eta=524288\cdot 10^6 x^2
 \le \tfrac12\,10^{13}x^2=x\delta/2 .
\]

To see that these changes suffice, put \(d=\lceil n/2\rceil\) and
\[
 T=\sum_{j=0}^{d-1}\frac{|p_j(x)|}{n-j}.
\]
The lower mass estimate in Lemma~\ref{fourier:mass} gives
\[
 T\ge \frac{A_d(x)}n\ge\frac{|Z_n(x)|}{128n}>0,\qquad
 |p_n(x)|\le\frac{\eta|Z_n(x)|}{n}\le128\eta T
\]
by \eqref{rise:quadratic}. Precisely the indices \(i=n-j\) with
\(0\le j<d\) satisfy \(n/2<i\le n\). At these indices choose
\[
 \Delta s_{n-j}=\frac{p_n(x)}{T}
     \frac{\overline{p_j(x)}}{|p_j(x)|}
 \quad\text{if }p_j(x)\ne0,
\]
and use zero for all remaining changes. These increments have modulus
at most \(128\eta\). By the exact variation formula of
Section~\ref{sec:prelim}, the new terminal coefficient is
\[
 p_n(x)-\sum_{j=0}^{d-1}
        \frac{\Delta s_{n-j}\,p_j(x)}{n-j}=0 .
\]
Indeed two changed indices already have sum greater than \(n\),
so no higher terms in the increments contribute. The control
criterion now gives
\[
 R_n\le r=c-\frac{\delta^2}{2\cdot10^{26}}
       \le c-\frac{\delta^2}{10^{27}} .
\]
\end{proof}

\subsection{A common phase on two consecutive blocks}

Fix an integer \(1\le\ell\le n\). In this subsection and the next,
suppose that \(1/2\le c\le0.695\) and
\begin{equation}\label{rise:shifts}
 |s_i|\le c\quad(1\le i\le n+3\ell-2),\qquad
 p_n=p_{n+1}=\cdots=p_{n+3\ell-2}=0 .
\end{equation}
Write
\[
 t=\frac{\ell}{n},\qquad \delta=\frac{t^6}{10^{10}} .
\]
We will rule out
\begin{equation}\label{rise:small}
 |P_n|\ge(c-\delta)A .
\end{equation}
For any \(I\subseteq[0,n)\) of integer indices and \(|u|=1\), use
\[
 A_I=\sum_{j\in I}f_j,\qquad P_I=\sum_{j\in I}p_j,\qquad
 E(I,u)=\sum_{j\in I}|p_j-f_ju|.
\]
All intervals of indices below consist of integers. For \(a=0,1,\ldots\)
let
\[
 I_a=[a\ell,(a+2)\ell)\cap[0,n).
\]

\begin{lemma}\label{rise:local}
Under \eqref{rise:shifts} and \eqref{rise:small}, for each \(a\)
there is a complex number \(u_a\) with \(|u_a|=1\) such that
\[
 E(I_a,u_a)\le \frac{t^3}{10^4} A .
\]
\end{lemma}

\begin{proof}
The Euler recurrence at \(n+h\) and the vanishing in
\eqref{rise:shifts} give
\begin{equation}\label{rise:rows}
 P_n=\sum_{j=0}^{n-1}p_j s_{n+h-j}
       \qquad(0\le h\le 3\ell-2).
\end{equation}
Choose \(|\omega|=1\) with \(\omega P_n=|P_n|\). For the entries
of these rows set
\[
 D_{h,j}=c f_j-\Re(\omega p_j s_{n+h-j}) .
\]
Each entry is nonnegative. By \eqref{rise:rows} and
\eqref{rise:small}, every row has sum
\[
 \sum_{j=0}^{n-1}D_{h,j}=cA-|P_n|\le\delta A .
\]

Take \(a\ell<n\). For each integer \(0\le r<\ell\), select the
entries with \(j\in I_a\) and \(h=j-a\ell+r\). These are valid
rows since \(0\le j-a\ell\le 2\ell-1\) and \(r\le\ell-1\).
The power index \(n+h-j=n-a\ell+r\) is constant along this selection.
Thus
\begin{align*}
 \sum_{j\in I_a} D_{j-a\ell+r,j}
 &= c A_{I_a}-\Re\bigl(\omega s_{n-a\ell+r}P_{I_a}\bigr)\\
 &\ge c\bigl(A_{I_a}-|P_{I_a}|\bigr).
\end{align*}
For a fixed \(j\) the selected rows are distinct as \(r\) varies.
Summing in \(r\) and then including all the unselected nonnegative
entries yields
\[
 \ell c\bigl(A_{I_a}-|P_{I_a}|\bigr)
 \le \sum_{h=0}^{3\ell-2}\sum_{j=0}^{n-1}D_{h,j}
 \le (3\ell-1)\delta A .
\]
Since \(c\ge1/2\), this implies
\begin{equation}\label{rise:defect}
 A_{I_a}-|P_{I_a}|\le 6\delta A .
\end{equation}
The same bound holds for the empty intervals with \(a\ell\ge n\).

Choose \(u_a=P_{I_a}/|P_{I_a}|\) when \(P_{I_a}\ne0\), and
\(u_a=1\) otherwise. The identity
\[
 |p_j-f_j u_a|^2=2f_j\bigl(f_j-\Re(p_j\overline{u_a})\bigr)
\]
also holds for \(f_j=0\). Applying Cauchy--Schwarz to the sum
of the square roots and using \eqref{rise:defect} and \(A_{I_a}\le A\)
gives
\begin{align*}
 E(I_a,u_a)^2
 &\le 2A_{I_a}\bigl(A_{I_a}-|P_{I_a}|\bigr)\\
 &\le 12\delta A^2
   =\frac{12}{10^{10}}t^6A^2
   \le\frac{t^6}{10^8}A^2 .
\end{align*}
This proves the lemma.
\end{proof}

\subsection{Propagation through the overlaps}

To compare \(u_a\) and \(u_{a+1}\) we need a lower bound for the
mass of \(I_a\cap I_{a+1}\). We obtain it by induction on the
length of the initial interval where the coefficients are aligned.

\begin{lemma}\label{rise:many}
Under \eqref{rise:shifts} one has
\[
 |P_n|<(c-\delta)A,\qquad
 R_n\le c-\frac{(\ell/n)^{12}}{10^{47}} .
\]
\end{lemma}

\begin{proof}
Assume \eqref{rise:small} and choose the phases in
Lemma~\ref{rise:local}. For \(1\le j\le n\) the recurrence gives
\[
 j p_j=P_j-\sum_{v=0}^{j-1}s_{j-v}p_v,\qquad
 |P_j|-0.7 A_j\le j f_j\le 2 A_j .
\]
In particular \(A_{j+1}=A_j+f_j\le (j+2)A_j/j\).
Thus \(A_j/(j(j+1))\) is nonincreasing, and
\begin{equation}\label{rise:mass}
 A_j\ge\frac{j(j+1)}{n(n+1)}A
     \ge\frac{j^2}{2n^2}A\qquad(1\le j\le n).
\end{equation}

We prove by strong induction that
\begin{equation}\label{rise:align}
 |P_k|\ge \frac45 A_k \qquad(\ell\le k\le n).
\end{equation}
Fix \(k\) in this range and suppose the claim holds for
\(\ell\le j<k\). If \((a+2)\ell\le k\), the intersection
\[
 J_a=I_a\cap I_{a+1}=[(a+1)\ell,(a+2)\ell)
\]
contains exactly \(\ell\) indices. Each satisfies \(\ell\le j<k\).
The induction hypothesis, the recurrence and \eqref{rise:mass} imply
\[
 j f_j\ge (4/5-0.7)A_j
       \ge \frac{j^2}{20n^2} A ,
 \qquad f_j\ge \frac{\ell}{20n^2}A .
\]
Summing over the \(\ell\) indices gives
\(A_{J_a}\ge t^2A/20\). On the intersection we can compare both
phases to the same coefficients. By the triangle inequality,
\begin{align*}
 \frac{t^2A}{20}|u_{a+1}-u_a|
 &\le \sum_{j\in J_a}|f_j u_{a+1}-f_j u_a|\\
 &\le E(I_{a+1},u_{a+1})+E(I_a,u_a)
 \le \frac{2t^3}{10^4} A .
\end{align*}
Thus \(|u_{a+1}-u_a|\le t/250\) whenever \((a+2)\ell\le k\).

Put \(q=\lfloor k/\ell\rfloor\). Then \(1\le q\le n/\ell=1/t\).
For \(0\le a<q\) we may sum the consecutive differences up to \(a\)
because \((a+1)\ell\le k\). Hence
\[
 |u_a-u_0|\le \frac{at}{250}\le\frac{1}{250}.
\]
Partition \([0,k)\) into the intervals
\[
 B_a=[a\ell,(a+1)\ell)\quad(0\le a<q-1),\qquad
 B_{q-1}=[(q-1)\ell,k).
\]
Each \(B_a\) lies in \(I_a\), including the last one because
\(k<(q+1)\ell\). This also covers \(q=1\), when no comparison
of distinct phases is needed. For each piece we have
\[
 E(B_a,u_0)\le E(I_a,u_a)+ A_{B_a}|u_a-u_0| .
\]
The pieces are disjoint, so
\begin{align*}
 E([0,k),u_0)
 &\le q\frac{t^3}{10^4} A+\frac{A_k}{250}\\
 &\le \frac{t^2}{10^4} A+\frac{A_k}{250}
 \le \left(\frac{2}{10^4}+\frac{1}{250}\right) A_k .
\end{align*}
Here \(A_k\ge A_\ell\ge t^2A/2\) by \eqref{rise:mass}.
Since \(|u_0|=1\), we conclude that
\[
 |P_k|\ge A_k-|P_k-A_k u_0|
 \ge A_k-E([0,k),u_0)\ge \frac45 A_k .
\]
This proves \eqref{rise:align}, including the initial step \(k=\ell\).

At \(k=n\) we have reached a contradiction to
\(|P_n|\le cA\) from \eqref{rise:row}, since \(c\le0.695<4/5\)
and \(A>0\). Thus \eqref{rise:small} fails. Lemma~\ref{rise:gain}
now gives the second assertion because
\(\delta^2/10^{27}=t^{12}/10^{47}\).
\end{proof}

The exponent \(12\) comes from two estimates. If
\(cA-|P_n|\le\delta A\), the shifted rows give local errors at most
\(\sqrt{12\delta}\,A\). Each phase comparison divides by an overlap
mass of at least \(t^2A/20\), and there are at most \(1/t\)
comparisons. Thus a sufficiently small multiple of \(t^6\) for
\(\delta\) keeps the total change of phase small. The deformation
in Lemma~\ref{rise:gain} then gives a gain proportional to \(\delta^2\).

\subsection{From the integer window to the profile}

\begin{proof}[Proof of Theorem~\ref{rise:main}]
For \(m=n\) the assertion \eqref{rise:finite} follows from
\(W(n,n)=R_n\). It also holds if \(W(n,m)\ge0.695\).
In the remaining case put \(c=W(n,m)\). By monotonicity in \(m\)
and the half bound proved in Section~\ref{overrun:section},
\(1/2<R_n\le c<0.695\). Choose
\[
 H=\min\{m-n,n\},\qquad
 \ell=\left\lfloor\frac{H+2}{3}\right\rfloor
     =\left\lceil\frac{H}{3}\right\rceil .
\]
Since \(H\) is an integer in \([1,n]\), we have
\(1\le\ell\le n\) and \(3\ell-2\le H\le3\ell\).
The control criterion supplies \(|s_i|\le c\) through \(m\) with
\(p_n=\cdots=p_m=0\). Thus \eqref{rise:shifts} holds because
\(n+3\ell-2\le n+H\le m\). By Lemma~\ref{rise:many},
\[
 W(n,m)\ge R_n+\frac{(\ell/n)^{12}}{10^{47}} .
\]
The length of the observation window enters through
\[
 0\le 1-\frac nm=\frac{m-n}{m}
 \le \min\left\{\frac{m-n}{n},1\right\}
 =\frac Hn\le\frac{3\ell}{n}.
\]
Since \(3^{12}=531441<10^6\), this proves \eqref{rise:finite}.

For \(0<b\le1\) take \(m\to\infty\) with
\(n=\max\{1,\lfloor bm\rfloor\}\). We have \(n\to\infty\),
\(n/m\to b\), \(R_n\to\rho\) and \(W(n,m)\to L(b)\).
Theorem~\ref{start:main} on the even subsequence gives
\(\rho\le0.6937\). Hence
\[
 \rho+\frac{(1-b)^{12}}{10^{53}}
 \le 0.6937+10^{-53}<0.695 .
\]
Passing to the limit in \eqref{rise:finite} proves
\eqref{rise:profile} for \(b>0\), and continuity gives it at \(b=0\).
Since \(L(1)=\rho\), this also proves uniqueness of the minimum.
\end{proof}

\begin{corollary}\label{rise:criterion}
Let \(1\le n_j\le m_j\) with \(m_j\to\infty\). Then
\[
 W(n_j,m_j)\longrightarrow\rho
 \quad\Longleftrightarrow\quad
 \frac{n_j}{m_j}\longrightarrow1 .
\]
In particular, if \(n_j\to\infty\), then
\[
 W(n_j,m_j)-R_{n_j}\longrightarrow0
 \quad\Longleftrightarrow\quad
 m_j-n_j=o(n_j).
\]
\end{corollary}

\begin{proof}
If \(n_j/m_j\to1\), profile convergence gives the limit \(L(1)=\rho\).
Otherwise, for some \(\varepsilon>0\) a subsequence of the ratios
lies in \([0,1-\varepsilon]\). Passing to a further subsequence,
the ratios converge to some \(b\) in that interval. Along it the
values of \(W\) converge to \(L(b)\ge\rho+\varepsilon^{12}/10^{53}\).
This excludes convergence to \(\rho\) without any prior assumption
that the ratios converge. For \(n_j\to\infty\) we also have
\(R_{n_j}\to\rho\), and the equivalent ratio condition is
\(m_j/n_j-1\to0\).
\end{proof}

\section{Approach to the Cassels threshold}\label{cubic:section}

\begin{theorem}\label{cubic:main}
There is an absolute \(C\ge1\) such that for \(1\le n\le m\le 2n\)
\[
               (1-W(n,m))^3\le C(2-m/n).
\]
Consequently \((1-L(b))^3\le C(2-1/b)\) on \([1/2,1]\).
\end{theorem}

Put \(D=2n-m\) and \(c=W(n,m)\). When \(D=0\) apply the Cassels
equality, and when \(4D>n\) the result holds with \(C=4\).
Assume henceforth that \(1\le D\le n/4\). Use a minimizing tuple
and its rotated powers, setting \(u_j=1-s_j\) through \(m\), zero
thereafter. In \eqref{prelim:rec} this gives \(p_j=0\) for
\(n\le j\le m\). The bar over a series will conjugate only its
coefficients. Put \(Q=P\bar P=\sum q_j z^j\) and \(Z=P(1)\).
All implicit constants in this section are absolute.

\subsection{A positive series}

The logarithmic coefficients \(t_i=i[z^i]\log Q=2\Re u_i\) lie in
\([2(1-c),4]\) through \(m\). Thus the \(q_j\) are nonnegative and
\begin{equation}\label{cubic:positive}
   2(1-c)\sum_{j<m}q_j\le m q_m,\qquad
       |Z|^2\le5\e^{16}\sum_{j<m}q_j .
\end{equation}
The first inequality follows from the recurrence. For the second,
put \(l=\lfloor m/5\rfloor\), and form
\(B=\exp\sum_{i=1}^l t_i z^i/i\). Its coefficients are nonnegative
and bounded above by the corresponding \(q_j\).
Since \(B'(1)\le4l B(1)\), the mass in indices at least \(m\)
is at most \(4 B(1)/5\). Also
\(
 \sum_{l<i\le m}t_i/i\le4(m-l)/(l+1)\le16
\).
This proves \eqref{cubic:positive}.

\subsection{Separating the first \(D\) frequencies}
Write \(P=P_L P_H\), splitting the exponent at \(D\). Use \(Z_L,Z_H\)
for the values of these two factors at one, and \(b_i=[z^i]P_H\).
Define
\[
 K_j=\exp\left(\frac13\sum_{D<i\le j}\frac1i\right),\qquad
                        K=K_m\le(m/D)^{1/3}.
\]
We claim
\begin{equation}\label{cubic:mass}
               B_H:=\sum_{i=0}^m|b_i|\le28\e^2 K|Z_H|.
\end{equation}
For \(D<j\le m\), truncate the exponent of \(P_H\) at \(j\),
and call the value at one \(Z_{H,j}\). The coefficients up to \(j\)
are unchanged. Lemma~\ref{fourier:decay} for initial zeros and
\eqref{fourier:energy} at \(T=0\), now summed over the upper half,
give
\[
  \sum_{j/2<i\le j}|b_i|\le 4\e^2 K_j |Z_{H,j}|.
\]
This follows by Cauchy--Schwarz using \(i>j/2\) and at most
\(j\) terms. The values \(|Z_{H,j}|\) increase weakly with \(j\)
and are at least one. Whenever \(\lfloor j/2\rfloor\ge D\),
we have \(K_{\lfloor j/2\rfloor}/K_j\le\e^{-1/6}\le6/7\)
by retaining at least \(j/2\) terms of size at least \(1/j\)
in the harmonic difference. If \(\lfloor j/2\rfloor<D\) the
remaining prefix has mass one. Induction on \(j\), starting at
\(D\), proves \eqref{cubic:mass}.

\subsection{Removing the low frequencies after a cutoff}
Let \(\psi\) be a fixed smooth real function equal to zero on
\((-\infty,0]\) and one on \([1,\infty)\), with values in
\([0,1]\). Set
\[
      \chi_j=\psi((j-n+2D)/D),\qquad
      X=\frac{\sum_{j\ge0}\chi_j p_j z^j}{P_L}=\sum x_j z^j .
\]
We have \(x_j=0\) for \(j\le n-2D\). Moreover
\begin{equation}\label{cubic:cutout}
                     |x_j|\ll B_H/n\qquad (0\le j\le m).
\end{equation}
Here division by \(P_L\) is important. Estimating the original
coefficients absolutely would lose a factor at small \(D/n\).

For clarity we prove the needed estimate for that division.
Use the notation of \eqref{comm:identity} with \(P_L\) as the
series and grid size \(M=16D\). For a test \(\phi\) with
derivatives of orders one through five bounded by \(A\), write
\(g_h^\phi=[z^h](P_L^\phi/P_L)\). Then for \(h\ge1\)
\begin{equation}\label{cubic:kernel}
                    |g_h^\phi|\ll A\,D/(D+h)^2 .
\end{equation}
For \(h\le32D\) the bounds in \eqref{comm:layers}--\eqref{comm:geometric}
give \(16D|g_h^\phi|\ll A\), as required. For \(h>32D\) apply
\eqref{comm:identity} by induction on \(h\), uniformly in the
test function. There are at most \(D\) nonzero multipliers,
each of modulus at most two. The difference test has derivative
bounds \(2A\), and \(D+h-i\ge h\) for \(i\le D\). Relative to
the proposed bound, the inductive estimate costs at most
\[
                        \frac{4D}h\left(1+\frac Dh\right)^2<1.
\]
This proves \eqref{cubic:kernel} with one absolute constant.

Use \(\phi_i(t)=\psi(16t+(i-n+2D)/D)\), so that
\(\phi_i(h/(16D))=\chi_{i+h}\). Expanding \(P_H\) first gives
\(x_j=\sum_{i+h=j}b_i g_h^{\phi_i}\).
All the derivative bounds are absolute. Thus
\[
 |g_h^{\phi_i}|\le E_h,\qquad
 E_0=1,\quad E_h=C_0 D/(D+h)^2\quad(h\ge1)
\]
for an absolute \(C_0\). Both \(\sum E_h\) and \(\sup h E_h\)
are bounded. By the recurrence \(i|b_i|\le 2 B_H\) for \(i\le m\).
Writing \(j=i+h\) inside the sum gives
\[
 j|x_j|\le 2B_H\sum E_h+B_H\sup hE_h\ll B_H .
\]
Nonzero terms have \(j>n-2D\ge n/2\), proving \eqref{cubic:cutout}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{cubic:main}]
In a nonzero contribution to \(q_m\) both original indices are
less than \(n\). Since they sum to \(2n-D\), each is greater than
\(n-D\), where the cutoff is one. Consequently
\[
                     q_m=[z^m]\big((P_L\bar P_L)\,X\bar X\big).
\]
Through degree \(m\) a coefficient of \(X\bar X\) involves at most
\(3D\) nonzero terms by the support condition. The coefficients
of \(P_L\bar P_L\) are nonnegative and sum to \(|Z_L|^2\).
Using \eqref{cubic:cutout} and \eqref{cubic:mass}, we obtain
\[
          q_m\ll |Z_L|^2 D B_H^2/n^2
                 \ll |Z|^2 D K^2/n^2 .
\]
By \eqref{cubic:positive}, \(1-c\ll (D/n) K^2\).
Since \(K^3\le m/D\le2n/D\), cubing gives the desired bound.
Pass to the limit along ratios tending to any \(b>1/2\),
and use \(L(1/2)=1\) at the endpoint.
\end{proof}

\section{A linear gap below the Cassels threshold}\label{linear:section}

\begin{theorem}\label{linear:main}
For all integers \(n\le m\le 2n-2\),
\[
 W(n,m)\le 1-2^{-81}\left(2-\frac mn\right).
\]
In particular \(W(n,2n-2)\le 1-2^{-80}/n\) for every \(n\ge2\), and
\(L(b)\le 1-2^{-81}(2-1/b)\) for \(1/2<b\le1\).
\end{theorem}

The construction exploits a quadratic term in a logarithmic derivative.
Near the last power, very few pairs of coefficients can contribute to
that term. We weight each coefficient by an inverse square root of its
distance from the end, regularized at the scale \(2n-m\). The resulting
convolution stays large enough even when only one pair remains.

\subsection{The polynomial}

Put
\[
 D=2n-m,\qquad d=D/n,\qquad x_j=j/n,\qquad
 \eta=2^{-32},\qquad a=\eta^2d .
\]
Thus \(2\le D\le n\). Use the constant control \(s_j=1-a\), so that
\(P(z)=(1-z)^{-a}\), with coefficients \(p_j\). Define
\[
 \chi(x)=\max\{0,\min\{1,2-2x\}\},\qquad
 c_h=\prod_{\ell=1}^h(1-a/\ell),\quad c_0=1.
\]
For \(0\le j\le n\) set
\[
 \beta_j=\sqrt{\frac D{D+n-j}}\min\left\{1,\frac{8(n-j)}D\right\},
 \qquad
 v_j=\eta x_j\left(\frac{\beta_j^2}2+\ii\beta_j\right).
\]
Extend both sequences by zero outside this interval. In particular
\(v_0=v_n=0\). The desired polynomial is
\begin{equation}\label{linear:poly}
 B(z)=\sum_{j=0}^{n-1}\chi(x_j)p_j z^j+
       \frac1{n c_{2n}}\sum_{j=1}^{n-1}v_jz^j .
\end{equation}
Write \(U_k=[z^k]\,zB'(z)/B(z)\). Since \(B(0)=1\) and
\(\deg B<n\), the control criterion of Section~\ref{sec:prelim} gives
\[
 W(n,m)\le\max_{1\le k\le m}|1-U_k|.
\]
Indeed the exponential associated with controls \(1-U_k\) is \(B\).

\subsection{Dividing by the background series}

Write \(B/P=1+n^{-1}\sum_{j\ge1}V_jz^j\). We separate the two terms
of \eqref{linear:poly} after division by \(P\).

\begin{lemma}\label{linear:division}
There is a single \(\gamma\in[1,2]\) such that, with \(w_j=\gamma v_j\),
the coefficients \(V_j\) satisfy
\[
 \begin{aligned}
 V_j&=w_j+R_j+E_j, &
 |E_j|&\le100a\eta,\\
 |R_j|&\le4a, &
 |x_j R_j-a(\chi(x_j)-1)|&\le16a^2
 \end{aligned}
 \qquad(1\le j\le2n).
\]
\end{lemma}

\begin{proof}
For a test function \(\varphi\) with Lipschitz constant \(C\) on
\([0,\infty)\), put
\[
 R_k^\varphi=n[z^k]\frac{\sum_{j\ge0}\varphi(x_j)p_j z^j}{P(z)} .
\]
For \(k\ge1\), \eqref{comm:identity} gives
\[
 R_k^\varphi=a\,\frac{\varphi(x_k)-\varphi(0)}{x_k}
          +\frac ak\sum_{i=1}^{k-1}R_{k-i}^{\delta_{x_i}\varphi}.
\]
Since each difference has Lipschitz constant at most \(2C\), induction
on \(k\) for all tests gives \(|R_k^\varphi|\le aC/(1-2a)\).
Indeed the first term is bounded by \(aC\) and the second by
\(2a^2 C/(1-2a)\). Taking \(R_j=R_j^\chi\), \(C=2\), and \(x_j\le2\)
proves the asserted bounds for the first summand of \eqref{linear:poly}.

For the other summand, the positive numbers \(c_h\) are the coefficients
of \((1-z)^{a-1}\). Hence the coefficients of \(1/P\) are \(1\) and
\(c_h-c_{h-1}=-a c_{h-1}/h\) for \(h\ge1\). Set
\(\omega_h=c_{h-1}/c_{2n}\). Telescoping through \(2n\) gives
\begin{equation}\label{linear:inverse}
 V_j-R_j=v_j+a\sum_{h=1}^{2n}\omega_h\frac{v_j-v_{j-h}}h .
\end{equation}
Since \(c_h\) decreases,
\[
 c_D-c_{2n}=a\sum_{h=D+1}^{2n}\frac{c_{h-1}}h
     \le\frac{2na}D c_D=2\eta^2 c_D .
\]
Consequently
\[
 \gamma=1+a\sum_{h=D+1}^{2n}\frac{\omega_h}h
       =\frac{c_D}{c_{2n}}\in[1,4/3].
\]
Also \((h+1)c_h^2\) increases, since
\((1-a/h)^2\ge1-1/(2h)\ge h/(h+1)\). It follows that
\[
 \omega_h\le\frac43\sqrt{\frac{D+1}h}\le2\sqrt{\frac Dh}
   \quad(1\le h\le D),\qquad
 \omega_h\le2\quad(D<h\le2n).
\]

The sequence \(v\) is \(20\eta/D\)-Lipschitz in its index. On \([0,n]\)
the two factors of \(\beta\) are bounded by one and have Lipschitz
constants \(1/(2D)\) and \(8/D\). Thus \(\beta^2/2+\ii\beta\) has
Lipschitz constant at most \(18/D\) and modulus at most two.
Multiplication by \(j/n\) adds at most \(2/n\) to the constant, and the
zero endpoint values allow extension. The part of the sum in
\eqref{linear:inverse} with \(h\le D\), including the factor \(a\),
therefore costs at most
\[
  \frac{40a\eta}{\sqrt D}\sum_{h=1}^D h^{-1/2}\le80a\eta .
\]
Here and below we use \(\sum_{h=1}^L h^{-1/2}\le2\sqrt L\).

After extracting \(\gamma v_j\), it remains to bound the terms involving
\(v_{j-h}\) for \(h>D\). Put \(s=\max\{j-n,0\}\). Nonzero terms
have \(r=h-s\ge1\) and \(n-(j-h)\ge r\). Those with \(r\le D\)
number at most \(D\), and for \(r>D\) we have \(h\ge r\). Thus
\[
 \sum_{h=D+1}^{2n}\frac{|v_{j-h}|}{h}
 \le 2\eta\left(1+\sqrt D\sum_{r>D}r^{-3/2}\right)\le6\eta
\]
by integral comparison. This costs at most \(12a\eta\), proving the lemma.
\end{proof}

\subsection{The convolution near the edge}

For sequences indexed by \(1,\dots,2n\), use the truncated convolution
and norm
\[
 (f*g)_k=\frac1n\sum_{j=1}^{k-1} f_j g_{k-j},
 \qquad \|f\|_1=\frac1n\sum_{j=1}^{2n}|f_j|.
\]
Write \(\|f\|_\infty=\max_{1\le j\le2n}|f_j|\). In particular
\(\|f*g\|_\infty\le\|f\|_1\|g\|_\infty\).

\begin{lemma}\label{linear:pair}
We have \(\|w\|_1\le8\eta\sqrt d\) and
\(\|w*w\|_\infty\le64\eta^2d\). Moreover
\[
 Q_k=-\frac{x_k}{2}\Re((w*w)_k)
 \quad\text{satisfies}\quad
 Q_k\ge0,\qquad Q_k\ge 2^{-15}\eta^2d\quad(n/2<k\le m),
\]
where the first inequality holds throughout \(1\le k\le 2n\).
\end{lemma}

\begin{proof}
The first bound follows from \(|w_j|\le4\eta\beta_j\) and
\(\sum_{j=1}^{n-1}\beta_j\le2\sqrt{nD}\). For the second, let
\(S=2n-k\). For any nonzero summand the distances from the end are
\(r=n-j\) and \(S-r=n-(k-j)\). Hence
\[
 \sum_{j=1}^{k-1}\beta_j\beta_{k-j}
    \le D\sum_{r=0}^S\frac1{\sqrt{(1+r)(1+S-r)}}\le4D .
\]
For the last inequality double the sum over \(r\le S/2\), where
\(1+S-r\ge1+\lfloor S/2\rfloor\).

The sign follows directly from the choice of phase.
\[
 -\Re(w_jw_{k-j})
  =\gamma^2\eta^2x_jx_{k-j}\beta_j\beta_{k-j}
        (1-\beta_j\beta_{k-j}/4)\ge0 .
\]
If \(n/2<k\le m\), then \(D\le S<3n/2\). Select the integers
\[
 \left\lfloor\frac S2\right\rfloor\le r\le
 \left\lfloor\frac S2\right\rfloor+\left\lfloor\frac{S-1}8\right\rfloor .
\]
There are at least \(S/8\) choices. Both distances \(r,S-r\) are
at least \(D/8\), since \(r\le5S/8\) and \(\lfloor S/2\rfloor\ge S/4\).
They are at most \(15n/16\), since \(5S/8<15n/16\) and
\(\lceil S/2\rceil\le(3n+1)/4\le15n/16\).
Thus \(j=n-r\) and \(k-j\) are positive and both normalized indices
are at least \(1/16\). The linear factors in the definition of
\(\beta\) are one, so \(\beta_j\beta_{k-j}\ge D/(D+S)\ge D/(2S)\).
Summing just these contributions yields
\[
 Q_k\ge\frac14\cdot\frac1n\cdot\frac S8\cdot
       \frac{\eta^2}{256}\cdot\frac D{2S}\cdot\frac34
     =\frac3{65536}\eta^2d .
\]
\end{proof}

\subsection{Controlling the higher orders}

\begin{proof}[Proof of Theorem~\ref{linear:main}]
By Lemma~\ref{linear:division}, \(F=V-w\) satisfies
\(\|F\|_\infty\le5a\), so \(\|F\|_1\le10a\). Lemma~\ref{linear:pair}
and the convolution inequality give
\[
 \begin{aligned}
 \|V\|_1 &\le 9\eta\sqrt d,\\
 \|V*V-w*w\|_\infty
    &\le 2(5a)(8\eta\sqrt d)+(5a)(10a)\le130\eta^3d,\\
 \|V*V\|_\infty&\le65\eta^2d .
 \end{aligned}
\]
For \(1\le k\le m\), the formal logarithm of \(B/P\) gives
\[
 U_k=a+x_k\left(V_k-\frac12(V*V)_k+
          \sum_{\ell=3}^k\frac{(-1)^{\ell+1}}\ell (V^{*\ell})_k\right).
\]
Indeed each power of \(B/P-1\) contributes its normalized convolution
divided by \(n\), and logarithmic differentiation multiplies the
coefficient by \(k\). All terms of order at least three together have
modulus at most
\[
  2(65\eta^2d)\frac{9\eta\sqrt d}{1-9\eta\sqrt d}\le2^{12}\eta^3d
\]
by repeated application of the convolution inequality. In the linear term,
replace \(a+x_kR_k\) by \(a\chi(x_k)\) at cost at most \(16a^2\), and
omit \(x_kE_k\) at cost at most \(200a\eta\). In the quadratic term
replace \(V*V\) by \(w*w\). These estimates give
\[
 \left|U_k-\left(a\chi(x_k)+x_kw_k-\frac{x_k}2(w*w)_k\right)\right|
       \le2^{13}\eta^3d .
\]

Put \(Y_k=\Re(x_kw_k)=\gamma\eta x_k^2\beta_k^2/2\). Since
\(\chi(x_k)=1\) for \(k\le n/2\), Lemma~\ref{linear:pair} gives
\(a\chi(x_k)+Q_k\ge2^{-15}\eta^2d\) throughout the window. Therefore
\[
           \Re U_k\ge Y_k+2^{-16}\eta^2d .
\]
Also \(|x_kw_k|^2\le5\eta Y_k\) because
\(\gamma\le2\), \(\beta_k\le1\), and \(w_k\ne0\) requires \(x_k<1\).
The remaining terms in \(U_k\) have total modulus at most \(66\eta^2d\).
Thus
\[
 |U_k|^2\le10\eta Y_k+2(66\eta^2d)^2
           \le10\eta Y_k+2^{-18}\eta^2d .
\]
It follows that \( |1-U_k|^2\le 1-2^{-16}\eta^2d\).
Taking square roots gives \( |1-U_k|\le1-2^{-81}d\), as claimed.
The two consequences follow by substituting \(m=2n-2\) and by taking
\(n/m\to b>1/2\), respectively.
\end{proof}

\section{Finite extremizers and their later power sums}\label{finite:section}

For a minimizing tuple the first \(n\) power sums all have modulus
\(R_n=W(n,n)\). The coefficients of the associated polynomial
give positive weights that measure the excess in every subsequent
block, including blocks that overlap the first one.

\begin{theorem}\label{finite:main}
Let \(z=(z_1,\ldots,z_n)\) attain \(R=R_n\), with \(n\ge 1\).
Choose an entry \(\alpha\) of modulus one and put
\(y_\ell=z_\ell/\alpha\) and \(s_i=S_i(y)\) for all \(i\ge 1\).
Write
\[
 P(t)=\frac{\prod_{\ell=1}^n(1-y_\ell t)}{1-t}
     =\sum_{j=0}^{n-1}p_jt^j,\qquad
 w_i=|p_{n-i}|\quad(1\le i\le n),\qquad
 A=\sum_{i=1}^n w_i .
\]
Exactly one index has \(|z_\ell|=1\), and every other index has
\(0<|z_\ell|<1\). We have
\begin{equation}\label{finite:phase}
 |s_i|=R,\qquad w_i>0,\qquad s_i p_{n-i}=s_n w_i
 \qquad(1\le i\le n),
\end{equation}
and
\begin{equation}\label{finite:value}
 P(1)=s_n A,\qquad R=\frac{|P(1)|}{A}.
\end{equation}
For every integer \(k\ge 0\),
\begin{equation}\label{finite:shift}
 \sum_{i=1}^n w_i\bigl(|s_{i+k}|^2-R^2\bigr)
   =\sum_{i=1}^n w_i|s_{i+k}-s_i|^2 .
\end{equation}
If \(n\ge 2\), then \(0<R<1\) and both sides of
\eqref{finite:shift} are strictly positive for every \(k\ge 1\).
Consequently, for \(n\ge2\),
\begin{equation}\label{finite:blocks}
 \max_{k<j\le k+n}|S_j(z)|>R \qquad(k\ge 1).
\end{equation}
In particular, for \(n\ge 2\) the first omitted power satisfies
\begin{equation}\label{finite:next}
 |S_{n+1}(z)|^2-R^2
    =\sum_{i=1}^n w_i|s_{i+1}-s_i|^2>0 .
\end{equation}
\end{theorem}

The rotation in the theorem matters in the differences on the right
of \eqref{finite:shift}. The moduli on the left are unchanged by it.
For \(n=1\), the rotated tuple is \((1)\), all \(s_i=1\), and \(P=1\).
This proves the assertions for that case. We assume \(n\ge 2\) below.

\subsection{A first-order condition on the closed polydisk}

First allow arbitrary controls \(s_1,\ldots,s_n\) and view \(p_j\)
as a polynomial in these variables for \(0\le j\le n\).
By the coefficient characterization in Section~\ref{sec:prelim},
\[
 R=\min_{p_n(s)=0}\max_{1\le i\le n}|s_i|.
\]
We call any zero attaining this minimum a minimizing zero. The all-zero
controls give \(p_j=1\) through degree \(n\) by the Euler recurrence,
so \(R>0\). The tuple \((1,0,\ldots,0)\) gives \(R\le 1\).
In fact every minimizing zero is realized by a minimizing tuple
containing \(1\). In the reconstruction of Section~\ref{sec:prelim},
if the largest modulus were \(L>1\), scaling would bound the first
\(n\) power sums by \(R/L<R\). Thus \(L=1\).

Differentiating the formal exponential with respect to \(s_i\)
multiplies it by \(-t^i/i\). Comparing coefficients gives
\begin{equation}\label{finite:derivative}
 \frac{\partial p_j}{\partial s_i}=-\frac{p_{j-i}}{i}
 \quad(1\le i\le j),\qquad
 p_i=B_i(s_1,\ldots,s_{i-1})-\frac{s_i}{i}
\end{equation}
for a polynomial \(B_i\). Put \(u=(s_1,\ldots,s_{n-1})\) and
\(Q(u)=n p_n(u,0)\). Then
\[
 n p_n(s)=Q(u)-s_n,\qquad
 \partial_i Q(u)=-\frac{n}{i}p_{n-i}\quad(1\le i<n).
\]
In particular,
\begin{equation}\label{finite:minimum}
 |Q(u)|\ge R\qquad\text{whenever}\qquad
 \max_{i<n}|u_i|\le R .
\end{equation}
Indeed, if \(|Q(u)|<R\), continuity gives a real \(\lambda\in(0,1)\)
sufficiently close to one that \(|Q(\lambda u)|<R\).
The zero \((\lambda u,Q(\lambda u))\) would then have every
coordinate strictly inside the disk of radius \(R\).
It follows that \(Q(u)=s_n\) and \(|s_n|=R\) at any minimizing zero.

Fix such a zero. For \(1\le i<n\), let \(q\) denote the polynomial
obtained from \(Q\) by varying only its \(i\)-th coordinate.
Write \(\zeta=s_i\) and \(p=p_{n-i}\) at the chosen zero. For any
\(w\) with \(|w|\le R\), the segment \(\zeta+t(w-\zeta)\),
\(0\le t\le1\), stays in the disk. By \eqref{finite:minimum},
\[
 0\le \left.\frac{\dd}{\dd t}|q(\zeta+t(w-\zeta))|^2\right|_{t=0+}
   =-\frac{2n}{i}\Re\bigl(\overline{s_n}\,p(w-\zeta)\bigr).
\]
If \(p\ne0\), set \(w=s_n|p|/p\). This choice has modulus \(R\)
and yields
\[
 R^2|p|\le \Re(\overline{s_n}\,p\zeta)
        \le |\overline{s_n}\,p\zeta|\le R^2|p| .
\]
Equality forces \(p\zeta=s_n|p|\). This identity also holds if \(p=0\),
and the case \(i=n\) follows from \(p_0=1\). Thus at every minimizing
zero the phase identity in \eqref{finite:phase} holds, and taking
moduli gives \(|s_i|=R\) whenever \(p_{n-i}\ne0\).

\subsection{Excluding zero coefficients}

The possible vanishing of a partial derivative requires attention even
when the corresponding coordinate is on the boundary.

\begin{lemma}\label{finite:stationary}
Let \(f\) be a complex polynomial and let \(|\zeta|\le R\), \(R>0\).
Suppose that \(|f(w)|\ge |f(\zeta)|>0\) for \(|w|\le R\).
If \(f'(\zeta)=0\), then \(f\) is constant.
\end{lemma}

\begin{proof}
Otherwise, for some \(d\ge2\) and \(a\ne0\),
\[
 f(\zeta+h)=f(\zeta)+a h^d+O(|h|^{d+1}).
\]
If \(|\zeta|=R\), take directions \(v\) on the open unit semicircle
\(\Re(\overline{\zeta}v)<0\). For \(|\zeta|<R\), any open unit
semicircle will do. The arguments of \(v^d\) sweep an open interval
of length \(d\pi\ge 2\pi\), so some such \(v\) satisfies
\(\Re(\overline{f(\zeta)}a v^d)<0\).
For sufficiently small \(t>0\) the point \(\zeta+tv\) lies in the
disk, since in the boundary case its squared modulus is
\(R^2+2t\Re(\overline{\zeta}v)+t^2\). But
\[
 |f(\zeta+tv)|^2-|f(\zeta)|^2
   =2t^d\Re(\overline{f(\zeta)}a v^d)+O(t^{d+1})<0 ,
\]
a contradiction.
\end{proof}

Suppose now that \(p_{n-i}=0\) for some \(1\le i<n\) at a minimizing
zero. Then \(q'(\zeta)=0\), so \eqref{finite:minimum} and
Lemma~\ref{finite:stationary} give \(q\equiv s_n\).
Every replacement \(s_i=w\) with \(|w|\le R\) therefore gives another
minimizing zero, with the same terminal value \(s_n\).

Write \(r=n-i\). By \eqref{finite:derivative}, as \(w\) varies, the
coefficient \(p_i\) ranges over a disk of radius \(R/i>0\). If \(r=i\),
the identity \(q'\equiv0\) forces \(p_i\equiv0\), which is impossible.
If \(r\ne i\), the coordinate \(s_r\) stays fixed. Applying the phase
identity at index \(r\) to each of these minimizing zeros gives
\[
 s_r p_i=s_n|p_i|.
\]
A choice with \(p_i\ne0\) forces \(|s_r|=R>0\). The whole disk of
values of \(p_i\) would then lie on the ray of nonnegative multiples
of \(s_n/s_r\), again impossible. This proves \eqref{finite:phase}
for every minimizing zero. It also gives \(R<1\), since otherwise
the constant controls \(s_i=1\) from \((1,0,\ldots,0)\) would be
minimizing with \(p_1=0\).

\subsection{The unit point and the value}

Return to the tuple in the theorem. After rotation the full sequence
of powers gives precisely \(P(t)\) by the formal product identity in
Section~\ref{sec:prelim}. Thus \(p_j=0\) for \(j\ge n\), and the first
\(n\) rotated powers form a minimizing zero. At index \(n\) the
Euler recurrence yields
\[
 P(1)=\sum_{i=1}^n p_{n-i}
     =\sum_{i=1}^n s_i p_{n-i}=s_n A\ne0.
\]
Taking moduli gives \eqref{finite:value}. A second occurrence of
\(\alpha\) would leave a factor \(1-t\) in \(P\), contradicting
\(P(1)\ne0\). Furthermore \(p_{n-1}\ne0\), so
\((1-t)P(t)\) has degree \(n\). Hence none of the \(n\) parameters
can be zero.

To rule out a different entry on the unit circle, write
\(S_i=S_i(z)\). Each possible choice of \(\alpha\) gives
\(s_i=\alpha^{-i}S_i\) and \(p_1=1-s_1\). Substituting into
\eqref{finite:phase} at \(i=n-1\) gives
\[
 S_{n-1}(\alpha-S_1)=S_n|\alpha-S_1|,
 \qquad |\alpha-S_1|>0 .
\]
Thus \(\alpha=S_1+t v\) with \(v=S_n/S_{n-1}\), \(|v|=1\)
and \(t>0\). The equation \(|\alpha|=1\) becomes
\[
 t^2+2t\Re(\overline{S_1}v)+|S_1|^2-1=0.
\]
Its constant term is negative because \(|S_1|=R<1\). There is just
one positive root, proving uniqueness of the unit index.

\subsection{An exact projection and strictness for every shift}

For any \(v=(v_1,\ldots,v_n)\in\C^n\) satisfying
\begin{equation}\label{finite:constraint}
 \sum_{i=1}^n p_{n-i}v_i=P(1),
\end{equation}
we have
\begin{equation}\label{finite:projection}
 \sum_{i=1}^n w_i|v_i|^2
    =R^2 A+\sum_{i=1}^n w_i|v_i-s_i|^2.
\end{equation}
Indeed, \eqref{finite:phase} and \(|s_i|=|s_n|=R>0\) give
\(w_i\overline{s_i}=\overline{s_n}p_{n-i}\).
Both \(v\) and the initial block \(s\) satisfy
\eqref{finite:constraint}, so
\[
 \sum_{i=1}^n w_i\overline{s_i}(v_i-s_i)
    =\overline{s_n}\sum_{i=1}^n p_{n-i}(v_i-s_i)=0 .
\]
Expanding \(|s_i+(v_i-s_i)|^2\) gives \eqref{finite:projection}.

For \(k\ge0\), the recurrence at order \(n+k\) reduces to
\[
 0=\sum_{j=0}^{n-1}(1-s_{n+k-j})p_j ,
\]
since \(p_j=0\) for \(j\ge n\). Hence \(v_i=s_{i+k}\) satisfies
\eqref{finite:constraint}, proving \eqref{finite:shift}.

Suppose that the right side of \eqref{finite:shift} vanishes for
some \(k\ge1\). Positivity of every weight gives \(s_{i+k}=s_i\)
for \(1\le i\le n\). Writing out the power sums and testing the
monomials \(F(t)=t^{i-1}\), we get
\[
 \sum_{\ell=1}^n (y_\ell^k-1)y_\ell F(y_\ell)=0 .
\]
By linearity this holds for every polynomial \(F\) of degree at most
\(n-1\). Choose a nonunit value \(u\) among the \(y_\ell\), which
exists since \(n\ge2\). The polynomial
\[
 F(t)=\prod_{\{\ell\,\mid\,y_\ell\ne u\}}(t-y_\ell)
\]
has degree at most \(n-1\) and \(F(u)\ne0\). If \(m_u\) is the
multiplicity of \(u\), the sum becomes
\(m_u(u^k-1)uF(u)\), nonzero since \(0<|u|<1\).
This proves strict positivity, including when interior values are
repeated. The left side now gives \eqref{finite:blocks}. For \(k=1\)
only the term \(i=n\) survives on that side, and \(w_n=1\),
which proves \eqref{finite:next} and completes the proof of
Theorem~\ref{finite:main}.

\begin{corollary}\label{finite:longer}
If \(n\ge2\) and \(m>n\), then \(W(n,m)>R_n\).
\end{corollary}

\begin{proof}
A tuple attaining \(W(n,m)\le R_n\) would also attain \(R_n\)
on the first \(n\) powers, contradicting \eqref{finite:next}.
\end{proof}

\begin{corollary}\label{finite:fixed}
Let \(Y\) be the set of distinct nonunit values of the rotated tuple,
with multiplicities \(m_u\). For any complex coefficients \(a_u\), put
\(v_i=1+\sum_{u\in Y}a_u u^i\). Then \eqref{finite:projection}
holds and \(\max_{1\le i\le n}|v_i|\ge R_n\), with equality precisely
when \(a_u=m_u\) for every \(u\in Y\).
\end{corollary}

\begin{proof}
Each \(u\in Y\) is nonzero and \(P(1/u)=0\), so
\(\sum_{i=1}^n p_{n-i}u^i=u^nP(1/u)=0\). This gives
\eqref{finite:constraint} and hence \eqref{finite:projection}.
The latter implies the lower bound, with equality only if \(v_i=s_i\)
for all \(i\), since every weight is positive. In that case
\(\sum_{u\in Y}(a_u-m_u)u F(u)=0\) for every polynomial \(F\)
of degree at most \(n-1\). Isolating each \(u\) by taking
\(F(t)=\prod_{v\in Y\setminus\{u\}}(t-v)\) gives \(a_u=m_u\).
These choices recover the original powers and attain equality.
\end{proof}

\section{A radial lower bound for the first power sums}\label{radial:section}

\begin{theorem}\label{radial:main}
Let \(n\ge1\) and \(z\in\C^n\). If at least one coordinate has
modulus at least \(1\), then
\[
                 \max_{1\le j\le n}|S_j(z)|>\frac{27}{50}.
\]
In particular \(R_n>27/50\) for every \(n\ge1\), and
\(\rho\ge27/50\).
\end{theorem}

We shall average the rows of the Euler recurrence at a variable
radius \(r\). Each row has a complex mean \(H_i\) of coefficient
phases. The two quantities we track are the modulus \(h\) of the
average of these means and their mean square \(\mu\). The recurrence
constrains the derivatives of \(h\) and \(\mu\) jointly. We also need
a lower bound on \(h\) when \(\mu\) is large and \(h\) is stationary.
For this we compare two rows at a time, weighting the comparison by
the product of their indices. The resulting estimate retains a term
in the derivative of \(\mu\), which allows the two arguments to be
combined.

\subsection{The radial distribution of the rows}

All terminating decimals in this section are exact. Set
\[
                  c=.54,\qquad G=c^2=.2916 .
\]
If the power sums in the theorem all had modulus at most \(c\),
division of the tuple by a coordinate of maximal modulus would
preserve these bounds and give a tuple in the closed unit polydisk
with an entry equal to \(1\). By the coefficient criterion of
Section~\ref{sec:prelim}, it therefore suffices to rule out
\(p_n=0\) for controls \(|s_j|\le c\), \(1\le j\le n\).
Assume such a zero throughout the argument. Extend the controls by
\(s_j=0\) for \(j>n\), which leaves \(p_n\) unchanged. Thus
\[
 P(t)=\frac{1}{1-t}
       \exp\left(-\sum_{j=1}^n\frac{s_jt^j}{j}\right)
     =\sum_{j\ge0}p_jt^j\qquad (|t|<1).
\]
In particular \(P\) has no zeros in the open disk.

Write \(f_j=|p_j|\) and \(p_j=f_j\eta_j\) with \(|\eta_j|=1\),
choosing the phase arbitrarily at a zero. In this section \(u_i\) will denote the squared modulus of a row
mean, replacing the notation in \eqref{prelim:rec}. In row \(i\ge1\), let
\[
 \begin{aligned}
 A_i&=\sum_{j<i}f_j, &
 H_i&=\frac{1}{A_i}\sum_{j<i}p_j,\\
 U_i&=\frac{1}{A_i}\sum_{j<i}s_{i-j}p_j, &
 \alpha_i&=\frac{1}{A_i}\sum_{j<i}s_{i-j}f_j .
 \end{aligned}
\]
The sums start at \(j=0\), so \(A_i\ge f_0=1\). Introduce
\[
      u_i=|H_i|^2,\qquad w_i=\frac{i f_i}{A_i},\qquad
      \zeta_i=G-|U_i|^2.
\]
By the Euler recurrence and \(A_{i+1}=A_i+f_i\),
\begin{equation}\label{radial:row}
     w_i\eta_i=\frac{i p_i}{A_i}=H_i-U_i,\qquad
     \frac{A_{i+1}}{A_i}=1+\frac{w_i}{i}.
\end{equation}
We have \(|H_i|\le1\), \(|U_i|,|\alpha_i|\le c\), and hence
\(0\le u_i\le1\), \(0\le w_i\le1.54\) and \(\zeta_i\ge0\).
Most importantly, \(u_1=1\), whereas \(p_n=0\) gives \(H_n=U_n\)
and \(u_n\le G\).

For \(0\le r<1\) put
\begin{equation}\label{radial:weights}
 F(r)=\sum_{j\ge0}f_jr^j,\qquad
 q_i=q_i(r)=\frac{(1-r)A_i r^{i-1}}{F(r)}
 \qquad (i\ge1).
\end{equation}
The bound \(f_j\le j+1\) follows by induction, since
\(i f_i\le2A_i\le 2\sum_{j<i}(j+1)=i(i+1)\) in the induction step.
Thus all series below with polynomially bounded row factors converge
absolutely, and the power series may be differentiated term by term
on compact subintervals of \(0\le r<1\).
Geometric summation gives
\[
   \sum_{i\ge1} A_i r^{i-1}=\frac{F(r)}{1-r},\qquad
   \sum_{i\ge1} A_i H_i r^{i-1}=\frac{P(r)}{1-r}.
\]
In particular \(q_i\) form a probability distribution. Use
\(\mathbb E_r,\mathbb P_r,\operatorname{Var}_r,\operatorname{Cov}_r\)
for expectation, probability, variance and covariance on the rows,
omitting the subscript at a fixed radius. Define
\[
 \begin{aligned}
 h&=|\mathbb E H|=\frac{|P(r)|}{F(r)}, &
 \mu&=\mathbb E u,\\
 \alpha&=\mathbb E\alpha_i=(1-r)\sum_{j\ge1}s_jr^{j-1}, &
 \omega&=\mathbb E w .
 \end{aligned}
\]
The formula for \(\alpha\) follows by setting \(i=j+\ell\) in the convolution
for \(A_i\alpha_i\) and summing \(f_jr^j\) first. By
Cauchy--Schwarz and the nonvanishing of \(P\), \(0<h^2\le\mu\le1\).
Also \(|\alpha|\le c\), and \(h(0)=\mu(0)=1\) since \(q_1(0)=1\).

For \(0<r<1\) write \(D=(1-r)\dd/\dd r\). We will use
\begin{equation}\label{radial:derivs}
 \begin{aligned}
   D\log h&=1-\omega-\Re\alpha,\\
   D\mu&=\mathbb E\big[(i+w_i)(u_{i+1}-u_i)\big]
                   +\operatorname{Cov}(w,u).
 \end{aligned}
\end{equation}
Indeed \(D F=\omega F\) by the formula for \(w_i\), and
\(D P=(1-\alpha)P\) by the exponential formula. This proves the
first identity since \(D\log|P|=\Re(D P/P)\). For the second,
\[
 D\log q_i=\frac{(1-r)(i-1)}{r}-1-\omega,\qquad
 \mathbb E[(i+w_i)u_{i+1}]=\frac1r\mathbb E[(i-1)u_i].
\]
The index shift uses \((i+w_i)A_i=iA_{i+1}\). Thus
\(D\mu=\mathbb E[(i+w_i)u_{i+1}-(i+\omega)u_i]\), as claimed.

\subsection{Coupling the two derivatives}

Two estimates come from a single row. One measures the correlation
of the control with the coefficient phase. The other bounds the
decrease of the squared modulus from that row to the next.

\begin{lemma}\label{radial:rows}
For every \(i\ge1\) we have
\begin{align}
 2(1-w_i-\Re\alpha_i)
 &\ge (1-w_i)^2+
      \big(\sqrt{1-u_i}-\sqrt{\zeta_i}\big)^2-G,
       \label{radial:covariance}\\
 (i+w_i)(u_{i+1}-u_i)
 &\ge (w_i-u_i)^2+\zeta_i-G+u_i(1-u_i).
       \label{radial:increment}
\end{align}
\end{lemma}

\begin{proof}
Within row \(i\), give \(j<i\) probability \(f_j/A_i\). Under
this law the variables \(s_{i-j}\eta_j\) and \(\eta_j\) have means
\(U_i\) and \(H_i\). Their mean squared deviations from these means
are at most \(\zeta_i\) and exactly \(1-u_i\), respectively. The
product of the first variable and the conjugate of the second has mean
\(\alpha_i\). Applying Cauchy--Schwarz to the centered variables gives
\[
           |\alpha_i-U_i\overline{H_i}|
                         \le\sqrt{(1-u_i)\zeta_i}.
\]
By \eqref{radial:row},
\(2\Re(U_i\overline{H_i})=u_i+G-\zeta_i-w_i^2\).
Substituting this into the upper bound on \(\Re\alpha_i\) gives
\eqref{radial:covariance}.

Next, \(A_{i+1}H_{i+1}=A_iH_i+p_i\) yields
\begin{equation}\label{radial:step}
 (i+w_i)(H_{i+1}-H_i)=(1-w_i)H_i-U_i
                     =w_i\big((1-w_i)\eta_i-U_i\big).
\end{equation}
Writing \(\Delta H_i=H_{i+1}-H_i\), we find
\[
 \begin{aligned}
 (i+w_i)(u_{i+1}-u_i-|\Delta H_i|^2)
    &=2(1-w_i)u_i-2\Re(U_i\overline{H_i})\\
    &=(w_i-u_i)^2+\zeta_i-G+u_i(1-u_i).
 \end{aligned}
\]
Dropping the nonnegative displacement term gives
\eqref{radial:increment}.
\end{proof}

Put
\[
   \Gamma=G-\mu(1-\mu)+\tfrac14\operatorname{Var}(u),\qquad
   \sigma=\operatorname{Var}(w-u/2).
\]
The same variance \(\sigma\) that improves the lower bound on
\(D\mu\) will also enter the comparison between pairs of rows.

\begin{lemma}\label{radial:coupled}
For \(0<r<1\) we have
\begin{equation}\label{radial:slope}
        D\mu\ge \sigma+\mathbb E\zeta+(\omega-\mu)^2-\Gamma .
\end{equation}
For every \(\lambda\ge0\),
\begin{equation}\label{radial:drift}
 (1+\lambda)(2D\log h+\lambda D\mu)
    \ge -G+2(1-\mu-G)\lambda-\Gamma\lambda^2 .
\end{equation}
\end{lemma}

\begin{proof}
Averaging \eqref{radial:increment} and using \eqref{radial:derivs}
gives
\[
 D\mu\ge (\omega-\mu)^2+\mathbb E\zeta-G+\mu(1-\mu)
            +\operatorname{Var}(w)-\operatorname{Cov}(w,u).
\]
Here \(\operatorname{Var}(w-u)+\operatorname{Cov}(w,u)
-\operatorname{Var}(u)=\operatorname{Var}(w)-\operatorname{Cov}(w,u)\).
The last two terms in the display equal
\(\sigma-\operatorname{Var}(u)/4\), proving \eqref{radial:slope}.

Averaging \eqref{radial:covariance} gives
\[
  2D\log h\ge (1-\omega)^2+\operatorname{Var}(w)
       +\mathbb E\big[(\sqrt{1-u}-\sqrt{\zeta})^2\big]-G.
\]
Add \(\lambda\) times \eqref{radial:slope}. Completing the square
by \(a^2+\lambda b^2\ge\lambda(a-b)^2/(1+\lambda)\) yields
\[
 \begin{aligned}
 (1-\omega)^2+\lambda(\omega-\mu)^2
       &\ge \frac{\lambda}{1+\lambda}(1-\mu)^2,\\
 \operatorname{Var}(w)+\lambda\sigma
       &\ge \frac{\lambda}{4(1+\lambda)}\operatorname{Var}(u),\\
 \mathbb E\big[(\sqrt{1-u}-\sqrt{\zeta})^2\big]+\lambda\mathbb E\zeta
       &\ge \frac{\lambda}{1+\lambda}(1-\mu).
 \end{aligned}
\]
For the first and third inequalities use \(b=\mu-\omega\) and
\(b=-\sqrt{\zeta}\), respectively. The second follows by taking
\(a=w-\omega\), \(b=w-\omega-(u-\mu)/2\) and averaging.
After multiplication by \(1+\lambda\) the lower bound is
\[
 -(1+\lambda)(G+\lambda\Gamma)
  +\lambda\big((1-\mu)^2+1-\mu+\tfrac14\operatorname{Var}(u)\big).
\]
Expanding gives \eqref{radial:drift}.
\end{proof}

\subsection{Comparing pairs of rows}

The following estimate measures changes of \(H_i\) on the scale
of the row index. Its factor \(ij\) is useful because the first
moments with this extra weight can still be evaluated explicitly.

\begin{lemma}\label{radial:pairs}
For positive integers \(i,j\),
\begin{equation}\label{radial:pair}
             ij|H_i-H_j|^2\le .77^4(i-j)^2 .
\end{equation}
\end{lemma}

\begin{proof}
It suffices to prove the estimate for \(j=i+1\). Indeed, for \(i<j\),
the triangle inequality and Cauchy--Schwarz would then give
\[
 |H_i-H_j|^2
 \le (j-i)\sum_{\ell=i}^{j-1}|H_{\ell+1}-H_\ell|^2
 \le .77^4(j-i)\left(\frac1i-\frac1j\right).
\]
For the adjacent estimate write \(w=w_i\). When \(0\le w\le1\),
\eqref{radial:step} gives
\[
             (i+w)|H_{i+1}-H_i|\le w(1.54-w)\le .77^2.
\]
For \(w\ge1/2\) in this range,
\(\sqrt{i(i+1)}\le i+1/2\le i+w\). For \(0\le w\le1/2\) we use
\[
 \frac{\sqrt{i(i+1)}}{i+w}\le\frac{i+.5}{i+w}\le\frac{1.5}{1+w},
 \qquad
 \frac{1.5w(1.54-w)}{1+w}\le .52 < .77^2.
\]
The second comparison in the first chain follows from
\((i-1)(.5-w)\ge0\), and the bound by \(.52\) follows from
\[
 .52(1+w)-1.5w(1.54-w)=(.5-w)(1.04-1.5w).
\]

When \(w\ge1\), expand the first expression on the right of
\eqref{radial:step} using \(|H_i-U_i|=w\). Since \(u_i\le1\),
\[
 \begin{aligned}
 |(1-w)H_i-U_i|^2
 &=w\big(w+(w-1)u_i-w^2+|U_i|^2\big)\\
 &\le w\big(G-(w-1)^2\big)\le G+G^2/4<.77^4.
 \end{aligned}
\]
In the penultimate inequality the difference is
\((w-1-G/2)^2+(w-1)^3\). Again \(\sqrt{i(i+1)}\le i+w\),
completing the proof.
\end{proof}

Set
\[
          T_i=(1-r)i,\qquad m=1+r\omega,\qquad
          V=\operatorname{Var}(T).
\]

\begin{lemma}\label{radial:size}
For \(0<r<1\),
\begin{equation}\label{radial:bias}
 \begin{aligned}
 h^2|1+r(1-\alpha)|^2
  &\ge m^2\mu-.392r(1+\omega+2.5\sigma)\\
  &\qquad{}+r(m-.196r)D\mu .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The required first moments are
\[
 \mathbb E T=m,\qquad
 \mathbb E(TH)=(1+r(1-\alpha))\frac{P(r)}{F(r)},\qquad
 \mathbb E(Tu)=m\mu+rD\mu.
\]
For the first two identities, differentiate
\(\sum_{i\ge1}A_i r^i=rF(r)/(1-r)\) and
\(\sum_{i\ge1}A_i H_i r^i=rP(r)/(1-r)\) and multiply each derivative
by \((1-r)^2/F(r)\). Recall \(D F=\omega F\) and
\(D P=(1-\alpha)P\). Consequently
\(rD\log q_i=T_i-m\), so that
\[
           rD\mathbb E b=\operatorname{Cov}(T,b)
\]
for every fixed real sequence \(b_i\) of polynomial growth. This
gives the third identity. Since \(D T_i=-T_i\), differentiating
\(\mathbb E T=1+r\omega\) gives
\[
             -m+V/r=(1-r)\omega+\operatorname{Cov}(T,w).
\]
In particular,
\[
                V=r(1+\omega+\operatorname{Cov}(T,w)).
\]

Multiply \eqref{radial:pair} by \((1-r)^2q_iq_j/2\) and sum over
\(i,j\ge1\). Expanding the two squared differences gives
\[
          m\mathbb E(Tu)-|\mathbb E(TH)|^2\le .77^4 V.
\]
To control \(V\), split \(w\) as \(w-u/2\) plus \(u/2\).
Cauchy--Schwarz and \(\operatorname{Cov}(T,u)=rD\mu\) give
\[
 \begin{aligned}
 \operatorname{Cov}(T,w)
   &\le\sqrt{V\sigma}+\tfrac12 rD\mu\\
   &\le V/10+2.5\sigma+\tfrac12 rD\mu .
 \end{aligned}
\]
Hence
\[
 .9V\le (1-r/10)V\le r(1+\omega+2.5\sigma+\tfrac12 rD\mu).
\]
As \(V\ge0\) and \(.77^4=.35153041<.392\cdot .9\), substitution
in the estimate for the two squared differences gives
\eqref{radial:bias}.
\end{proof}

\subsection{How fast can the row means fall?}

Let \(k\) be the first index with \(u_k\le G\). Such an index exists
by \eqref{radial:row} at \(n\). We need a radius where the average
has already fallen appreciably but the rows from \(k\) onwards
carry little mass. A bound on the speed of a single downward step
will give both properties.

Set
\[
 a=.204,\quad B(x)=\arctan\frac{x-1/2}{a},\quad
 J(x)=\frac{B(x)-B(G)}{a},\quad
 L_i=\sum_{i\le j<k}\frac1j\quad (i\ge1).
\]
We claim that
\begin{equation}\label{angle:time}
             J(u_i)\le L_i\qquad (1\le i\le k).
\end{equation}
Indeed, write \(x=u_i\), \(y=u_{i+1}\), \(w=w_i\). If
\(\delta=x-y>0\), then \eqref{radial:increment} gives
\[
 (i+w)\delta\le (x-1/2)^2+a^2-(w-x)^2
\]
since \(G-1/4<a^2\). The identity
\[
 (w-x)^2+(w-x+1/2)\delta
   =(w-x+\delta/2)^2+\delta(2-\delta)/4\ge0
\]
therefore yields \(0<i\delta\le a^2+(x-1/2)(y-1/2)\).
In particular the arctangent difference is on the principal branch, and
\[
 J(x)-J(y)=\frac1a\arctan
   \frac{a\delta}{a^2+(x-1/2)(y-1/2)}\le\frac1i .
\]
The inequality also holds when \(x\le y\), by monotonicity.
Summation and \(J(u_k)\le0\) prove \eqref{angle:time}.

Here are the three angle comparisons used below,
\begin{equation}\label{angle:numbers}
 J(.43)\ge2.279,\qquad J(.65)\ge7.009,\qquad J(1)\ge9.6 .
\end{equation}
For an exact check put \(A=\arctan(3/25)\), so
\(A\ge3/25-(3/25)^3/3=.119424\).
Each row of the following table gives \(dA\le B(x)-B(y)+\arctan z\).
\[
\begin{array}{cccc}
\toprule d&x&y&z\\\midrule
4&.43&G&.0123\\
12&.65&G&.0031\\
5&1&.65&.05\\\bottomrule
\end{array}
\]
To verify a row use \(p\oplus q=(p+q)/(1-pq)\). Starting at
\(v_1=3/25\), compute \(v_{j+l}=v_j\oplus v_l\) in the order
\(2,4,5,6=4+2,12=6+6\). In particular \(v_4=46200/89239\).
Direct substitution gives
\[
 v_d\le \bigl((x-1/2)/a\ \oplus\ (1/2-y)/a\bigr)\oplus z
\]
with all denominators positive. This proves the table by the addition
formula. Use \(\arctan z\le z\), adding the last comparison to
the bound for \(J(.65)\), to obtain \eqref{angle:numbers}.

We have \(9.6\le L_1\le 1+\log k\), hence \(k\ge4000\).
If \(i<k\) and \(u_i>.65\), then \(L_i>7\). For \(i\ge2\) use
\(L_i\le\log(k/(i-1))\) and \(\e^7>1090\) to get
\(i<1+k/1090\le k/850\). This last upper bound \(i\le k/850\)
holds for \(i=1\) as well. On \([G,1]\) the derivative of
\(x-.046516 J(x)\) has the sign of \((x-.43)(x-.57)\).
By \eqref{angle:numbers} the maximum of this function up to
\(.65\) is at most \(.324\), and on the whole interval it is at
most \(.554\). We conclude that for every \(i\ge1\)
\begin{equation}\label{angle:envelope}
 u_i\le .324+.046516 L_i
       +.23\,\mathbf 1_{\{850i\le k\}}+.676\,\mathbf 1_{\{i\ge k\}} .
\end{equation}

\begin{lemma}\label{angle:exit}
Under the standing assumption \(p_n=0\), there is an \(r_*\in(0,1)\)
such that
\[
 \mu(r_*)\le .46,\qquad
 \operatorname{Var}_r(u)\le(\mu(r)-G)(1-\mu(r))+.003
 \qquad(0\le r\le r_*).
\]
\end{lemma}

\begin{proof}
Take \(r_*=1-8.5/k\). By \eqref{radial:weights} the row law is the
law of \(j+Y\) where \(j\ge0\) has weights \(f_jr^j/F(r)\)
and \(Y\) is an independent geometric variable on the positive
integers with \(\mathbb P(Y>l)=r^l\) for integers \(l\ge0\). Thus
\(\mathbb P_r(i\le l)\le1-r^l\). At \(r=r_*\) this gives
\[
 \mathbb P_r(850i\le k)\le (1-r)\lfloor k/850\rfloor
                 \le (1-r)k/850=.01,\qquad
 \mathbb E_r L_i\le\sum_{j=1}^{k-1}\frac{1-r^j}j .
\]
For \(j\ge5\), convexity gives
\(1/j\le\log((j+1/2)/(j-1/2))\). Adding the first four terms
yields \(L_1\le\log k+25/12-\log(9/2)\le\log k+.58\).
The expansion of \(-\log(1-r)\) now gives
\[
 \mathbb E_r L_i
 \le \log k+.58+\log(1-r)+\frac{r^k}{k(1-r)}
 \le \log(8.5)+.58+\frac{\e^{-8.5}}{8.5}<2.73 .
\]

For \(0\le r\le r_*\), the ratio of successive row probabilities
is at most \(r_*(i+2)/i\) whenever the denominator is positive,
by \eqref{radial:row} and \(w_i\le2\). Hence the ratio of \(q_i\)
to the probability weights \((1-r_*)^3\binom{i+1}2 r_*^{i-1}\)
is nonincreasing, including at \(r=0\). Since both laws have total
mass one, each upper tail of the first is bounded by the corresponding
upper tail of the second. Indeed the average of the ratio on an
upper tail under the second law is at most the full average, one.
Summing the latter tail gives
\begin{align*}
 \mathbb P_r(i\ge k)
 &\le r_*^{k-1}\left(1+(k-1)(1-r_*)+
                 \frac{k(k-1)}2(1-r_*)^2\right)\\
 &\le \e^{-8.49}\left(1+8.5+8.5^2/2\right)<.0094 .
\end{align*}
All elementary exponential comparisons here can, for instance, be
checked with \(\sum_{j=0}^{40}x^j/j!\) at the positive arguments,
using the first omitted term divided by \(1-x/42\) to bound the error.

Taking expectations in \eqref{angle:envelope} at \(r_*\) gives
\[
 \mu(r_*)\le .324+.046516\cdot2.73+.23\cdot.01+.676\cdot.0094<.46 .
\]
Finally \((G-u_i)(1-u_i)\le G\mathbf1_{\{i\ge k\}}\).
Taking expectations for \(r\le r_*\) and using \(G\cdot.0094<.003\)
proves the variance assertion.
\end{proof}

\subsection{The minimum of a function of the two moments}

We now use the variance bound of Lemma~\ref{angle:exit}. Throughout
\(0\le r\le r_*\) it gives
\begin{equation}\label{radial:gamma}
 \Gamma\le \Gamma_0(\mu)
 :=G-\mu(1-\mu)+\tfrac14\big((\mu-G)(1-\mu)+.003\big).
\end{equation}
First consider a stationary point of \(h\) at which the mean square
is still large. The estimate for pairs of rows will prevent
cancellation in the mean of \(H\) at such a point.

\begin{lemma}\label{radial:stationary}
If \(0<r\le r_*\), \(\mu\ge.56\) and \(D\log h=0\), then \(h^2>.3\).
\end{lemma}

\begin{proof}
By \eqref{radial:derivs} and \(|\alpha|\le c\),
\[
      \Re\alpha=1-\omega,\qquad .46\le\omega\le1.54.
\]
Consequently
\begin{equation}\label{radial:factor}
 \begin{aligned}
 |1+r(1-\alpha)|^2
 &=(1+r)^2-2r(1+r)(1-\omega)+r^2|\alpha|^2\\
 &\le1-(1-G)r^2+2r(1+r)\omega .
 \end{aligned}
\end{equation}
At this stationary point the average of the left side of
\eqref{radial:covariance} is zero. Using
\((a-b)^2\ge\tfrac23a^2-2b^2\), whose remainder is
\((a-3b)^2/3\), we obtain
\[
 \begin{aligned}
 G&\ge (1-\omega)^2+\mathbb E\big[(\sqrt{1-u}-\sqrt{\zeta})^2\big]\\
  &\ge (1-\omega)^2+\tfrac23(1-\mu)-2\mathbb E\zeta .
 \end{aligned}
\]
Thus \(\mathbb E\zeta\ge ((1-\omega)^2-G)/2+.3333(1-\mu)\),
where we used \(1/3>.3333\) and \(\mu\le1\).
Combining \eqref{radial:slope} and \eqref{radial:gamma} gives
\[
 \begin{aligned}
 D\mu&\ge\sigma+B,\\
 B&=(\omega-\mu)^2-\Gamma_0(\mu)
        +\tfrac12\big((1-\omega)^2-G\big)+.3333(1-\mu).
 \end{aligned}
\]

Now \(m-.196r=1+r(\omega-.196)\ge1\). In \eqref{radial:bias}
the contribution of \(\sigma\) after this substitution is at least
\(r(1-.392\cdot2.5)\sigma\ge0\). Subtracting \(.3\) times
\eqref{radial:factor} yields
\[
 \begin{aligned}
 (h^2-.3)|1+r(1-\alpha)|^2&\ge K,\\
 K&=\mu m^2-.392r(1+\omega)\\
  &\qquad{}+r(m-.196r)B\\
  &\qquad{}-.3\big(1-(1-G)r^2+2r(1+r)\omega\big).
 \end{aligned}
\]
To check the sign, set
\(v=\mu-.56\in[0,.44]\) and \(x=\omega-.65\in[-.19,.89]\).
Viewing \(r,\mu,\omega\) as independent variables, expand the
quadratic in \(r\) as
\[
              K=(1-r)^2K_0+2r(1-r)K_1+r^2K_2 ,
\]
where
\[
 \begin{aligned}
 K_0&=.26+v,\\
 K_1&=.102964-.021x+.75x^2+1.3119v+.125v^2,\\
 K_2&=.002654512+.003548x+(2.571+1.5x)x^2\\
    &\qquad{}+(1.7393052-.2842x-x^2)v+(.3635+.25x)v^2.
 \end{aligned}
\]
All three are positive. For \(K_1\) use
\(.102964-.021\cdot .89>0\). In \(K_2\) the first two terms sum to
at least \(.002654512-.003548\cdot .19>0\). The three factors
multiplying \(x^2,v,v^2\) are bounded below, respectively, by
\[
  2.571-1.5\cdot .19,\qquad
  1.7393052-.2842\cdot .89-.89^2,\qquad
  .3635-.25\cdot .19 ,
\]
all positive. Thus \(K>0\), proving the lemma.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{radial:main}]
Since \(\mu(0)=1\) and \(\mu(r_*)\le.46\), continuity gives a first
\(r_1\in(0,r_*]\) at which \(\mu(r_1)=.46\). In particular
\(\mu\ge.46\) on \([0,r_1]\). Define on this interval
\[
        y=\max\{.56-\mu,0\},\qquad
        Q=\log h-y-11.5y^2.
\]
The correction to \(\log h\) makes its derivative combine with the
derivative of \(\mu\) in \eqref{radial:drift} when \(\mu<.56\).
At \(r_1\) we have \(y=.1\) and \(h^2\le\mu=.46\), so
\[
 Q(r_1)\le\tfrac12\log(.46)-.215
          <\tfrac12\log(.3)<0=Q(0).
\]
Indeed \(.3\exp(.43)>.3\sum_{j=0}^4(.43)^j/j!>.46\).
The continuous function \(Q\) attains its minimum at some
\(r\in(0,r_1]\).

If \(\mu(r)\ge.56\), then \(r<r_1\). Since \(Q\le\log h\) on the
whole interval with equality at \(r\), the function \(\log h\)
also has a minimum there. Hence \(D\log h=0\), even in the case
\(\mu(r)=.56\) where the correction can have a corner.
Lemma~\ref{radial:stationary} gives \(h^2>.3\), contradicting
\(Q(r)=\log h(r)\le Q(r_1)\).

If \(.46\le\mu(r)<.56\), the function \(Q\) is differentiable there.
With \(\lambda=2+46y\) we have \(2DQ=2D\log h+\lambda D\mu\).
Using \eqref{radial:drift} and \eqref{radial:gamma} and substituting
\(\mu=.56-y\) gives
\[
 \begin{aligned}
 2(1+\lambda)DQ
 &\ge -G+2(1-\mu-G)\lambda-\Gamma_0(\mu)\lambda^2\\
 &=.000104+y(4.417184-40.729384y)\\
 &\qquad{}+y^3(206.6964-1587y)>0 .
 \end{aligned}
\]
Both parentheses are positive for \(0\le y\le.1\). This contradicts
the nonpositive left derivative at a minimum with \(r>0\), including
the possible endpoint \(r=r_1\).

We have excluded the assumed zero of \(p_n\), proving the assertion
for the tuple. Since the minimum defining \(R_n\) is attained, the
strict inequality holds for \(R_n\) as well. Passing to the limit
gives \(\rho\ge27/50\).
\end{proof}

\section{Consequences and remaining questions}\label{sec:outlook}

\barhead{All attainable limits}
Prescribe any sequence of positive observation counts \(m\to\infty\).
Allowing \(1\le n\le m\) to vary, the set of possible limits of
\(W(n,m)\) is exactly \([\rho,1]\). Indeed, padding with zeros gives
\(R_m\le W(n,m)\le1\). Conversely, for any \(x\in[\rho,1]\) choose
\(b\in[1/2,1]\) with \(L(b)=x\) by continuity. Then
\(n=\lceil bm\rceil\) gives \(W(n,m)\to x\).
The same rounding argument for \(0<b\le1\), followed by continuity
at zero, shows uniqueness of the profile on its stated domain.

There is also an endpoint criterion dual to the one at \(\rho\).
For every such sequence of pairs,
\[
 W(n,m)\to1\quad\Longleftrightarrow\quad
             \max\{n/m,1/2\}\to1/2 .
\]
To see this, clamping the argument from below at \(1/2\) does
not change \(L\). The restriction of \(L\) to \([1/2,1]\) is
continuous and has a unique maximizer there, so the equivalence
follows by compactness and \eqref{main:uniform}.

\barhead{Computability}
Theorem~\ref{transfer:main} makes the limit a computable real
in principle. For fixed \(n\) the decision \(R_n\le c\) at
rational \(c\) is a sentence over the real closed field of reals,
by splitting powers into real and imaginary parts and squaring
moduli. Quantifier elimination and bisection compute \(R_n\)
to any prescribed accuracy. Combining this with \eqref{main:mod}
gives an algorithm for \(\rho\), with a prohibitive dimension
bound. This observation uses standard quantifier elimination and
is separate from the formal estimates.

\barhead{An external numerical consequence}
If one uses the upper bound \(\limsup R_n\le .6863607950\)
reported by Pinho in \cite[Appendix~B]{Bakeas}, then
\eqref{main:mod} at \(q=10^{12}\) gives
\[
      R_n\le .6863607950+.000005799936
           =.686366594936<.68637
                   \qquad(n\ge 10^{2760}).
\]
This supplies an explicit, very large threshold for the question on
p.~9 of that preprint, conditional on its numerical bound. We have
not used its certificate in the Lean proof. The unconditional
upper estimate proved here uses Appendix~\ref{start:section} only.

\barhead{What remains open}
Our estimates do not determine \(\rho\) or the best constant valid
in every finite dimension. Nor do they determine whether \(R_n\)
decreases, whether all diagonal extremizers are equivalent up to
the natural symmetries, or whether \(L\) is strictly decreasing
throughout \((1/2,1)\). Determining the order of \(1-L(b)\) as
\(b\downarrow1/2\) would already sharpen the picture at one end.
The gap between \eqref{main:mod} and an estimate useful at moderate
dimensions is another substantial issue.

The supplement develops the limiting coefficient function,
a first-half minimization formula and a compactness result for
near minimizers. Those additional analytic results are presented
as paper proofs.

\appendix
\section{A finite estimate for the diagonal problem}\label{start:section}

\begin{theorem}\label{start:main}
For every integer \(K\ge 10^{20}\),
\[
                   R_{2K}\le 0.6937 .
\]
\end{theorem}

We use the Bir\'o--Harcos construction. Bir\'o fixed the first half
of the power sums at a common complex value and used the freedom in
the second half to force a coefficient to vanish. His addendum reports
Harcos's computation giving \(\limsup R_n<0.69368\)
\cite[pp.~500--507]{BiroUpper}. Our purpose here is to give an explicit
finite threshold for a slightly weaker bound. We use a different
rational parameter and reduce the estimates for every such \(K\)
to the same two sums of eighteen terms. All decimals in this section
are exact rationals.

\subsection{The constant first half}

Put
\[
 c=0.6937,\qquad \gamma=0.433+0.54195\,\ii,\qquad
 \alpha=0.43299 .
\]
We have \(c^2-|\gamma|^2=0.0000208875>0\). For constant controls
\(s_j=z\), the series in Section~\ref{sec:prelim} is
\((1-w)^{z-1}\) in the variable \(w\). Its coefficients are
\[
 b_j(z)=\prod_{\ell=1}^{j}(1-z/\ell),\qquad b_0(z)=1 .
\]
Write \(b_j=b_j(\gamma)\) and \(\beta_j=b_j(\alpha)\).
Keep \(s_1,\ldots,s_K\) equal to \(\gamma\) and replace the other
\(K\) controls by \(s_{2K-j}\), \(0\le j<K\). The exact variation
formula from Section~\ref{sec:prelim} gives
\[
 p_{2K}= b_{2K}+\gamma\sum_{j=0}^{K-1}\frac{b_j}{2K-j}
                  -\sum_{j=0}^{K-1}s_{2K-j}\frac{b_j}{2K-j}.
\]
As the new controls vary independently in the closed disk of radius
\(c\), the last sum fills the disk centered at zero of radius
\(c\sum_{j<K}|b_j|/(2K-j)\). Indeed one may align the summands
in any direction and vary all their magnitudes by the same scale
factor in \([0,1]\). By the control criterion it suffices to show
\begin{equation}\label{start:goal}
 \left|b_{2K}+\gamma\sum_{j=0}^{K-1}\frac{b_j}{2K-j}\right|
     \le c\sum_{j=0}^{K-1}\frac{|b_j|}{2K-j}.
\end{equation}

\subsection{Two identities with the same weights}

Use \(j^{\underline r}=j(j-1)\cdots(j-r+1)\), with empty product one.
For \(0\le r\le K\), put
\[
 d_r=\frac{K^{\underline r}}{(2K)^{\underline r}},
 \qquad t_r=(-1)^r\binom{\gamma}{r}.
\]
\begin{lemma}\label{start:weights}
For \(z=\gamma\) or \(z=\alpha\) one has
\begin{align}
 b_{2K}&=b_K\sum_{r=0}^K t_r d_r ,\label{start:first}\\
 \sum_{j=0}^{K-1}\frac{b_j(z)}{2K-j}
       &=b_K(z)\sum_{r=1}^K\frac{d_r}{r-z} .\label{start:second}
\end{align}
\end{lemma}

\begin{proof}
Set \(a_j(x)=[w^j](1-w)^{-x}=\prod_{q=0}^{j-1}\frac{q+x}{q+1}\).
Multiplying the two series with exponents \(\gamma\) and \(-K-1\)
gives
\[
 a_K(K+1-\gamma)=\sum_{r=0}^K a_r(-\gamma)a_{K-r}(K+1).
\]
Here \(a_r(-\gamma)=t_r\). Division by \(a_K(K+1)\) gives
\eqref{start:first}, since cancellation in the products gives
\[
 \frac{a_K(K+1-\gamma)}{a_K(K+1)}=\frac{b_{2K}}{b_K},
 \qquad
 \frac{a_{K-r}(K+1)}{a_K(K+1)}=d_r .
\]
Here \(a_K(K+1)>0\), and \(b_K\ne0\) since \(\gamma\) is nonreal.

For \eqref{start:second}, use the finite expansion
\[
 \frac1{2K-j}=\sum_{r=1}^{K}
   \frac{j^{\underline{r-1}}}{(2K)^{\underline r}}
       \qquad(0\le j<K).
\]
After multiplication by \(2K-j\), each term is the difference of
\(j^{\underline{r-1}}/(2K)^{\underline{r-1}}\) and
\(j^{\underline r}/(2K)^{\underline r}\), and the last numerator
vanishes. Multiply the expansion by \(b_j(z)\) and sum in \(j\).
The recurrence for \(b_j(z)\) gives
\[
 (j+1)^{\underline r}b_{j+1}(z)-j^{\underline r}b_j(z)
      =(r-z)j^{\underline{r-1}}b_j(z).
\]
Consequently the inner sum in \(j\) equals
\(K^{\underline r}b_K(z)/(r-z)\), which proves the identity.
\end{proof}

The weights satisfy \((2K-r)d_{r+1}=(K-r)d_r\) for \(0\le r<K\).
In particular \(0\le d_r\le 2^{-r}\). The same recurrence shows that
\[
      (K+1)\sum_{r=1}^m d_r+(K-m)d_m=K \qquad (0\le m\le K).
\]
Indeed the left side has successive differences zero and equals \(K\)
at \(m=0\). Setting \(m=K\) bounds the total discrepancy between
\(d_r\) and \(2^{-r}\) by \(1/(K+1)\). Thus if \(|f_r|\le3\) and
\(K\ge10^{20}\), then
\begin{equation}\label{start:truncation}
 \left|\sum_{r=1}^K d_rf_r-\sum_{r=1}^{18}2^{-r}f_r\right|
 \le 3\left(\frac1{K+1}+2^{-18}\right)\le0.000012 .
\end{equation}
Here the second error term bounds the geometric tail after index 18.

\subsection{Rational estimates}

Set \(u_r=t_r+\gamma/(r-\gamma)\) and \(v_r=1/(r-\alpha)\) for
\(r\ge1\). Since \(t_0=1\) and
\(t_r=t_{r-1}(r-1-\gamma)/r\), the inequality \(|\gamma|<1\)
gives \(|t_r|\le1\) by induction. Both denominators have real part
at least \(1/2\), so \eqref{start:truncation} applies to both sequences.
Define real numbers \(A_m,B_m,C_m\) by
\[
 A_m+\ii B_m=1+\sum_{r=1}^m 2^{-r}u_r,\qquad
 C_m=\sum_{r=1}^m 2^{-r}v_r .
\]
The following integer checks give a short way to reproduce the
arithmetic. Write \(\gamma=x+\ii y\) and \(t_r=X_r+\ii Y_r\).
Start at \((X_0,Y_0,A_0,B_0,C_0)=(1,0,1,0,0)\).
For \(1\le r\le18\) set \(D_r=(r-x)^2+y^2\) and use
\[
\begin{aligned}
 rX_r&=(r-1-x)X_{r-1}+yY_{r-1},\\
 rY_r&=(r-1-x)Y_{r-1}-yX_{r-1},\\
 2^r(A_r-A_{r-1})&=X_r+\frac{x(r-x)-y^2}{D_r},\\
 2^r(B_r-B_{r-1})&=Y_r+\frac{ry}{D_r},\\
 2^r(C_r-C_{r-1})&=\frac1{r-\alpha}.
\end{aligned}
\]
Rational substitution gives the table below. Floors are taken only
for display, after computing the indicated terms.
\[
\begin{array}{rrrr}
\toprule
 m&\lfloor10^9 A_m\rfloor&\lfloor10^9 B_m\rfloor&\lfloor10^9 C_m\rfloor\\
\midrule
 6 &709683701&312410300&1117223895\\
 12&710110840&314037961&1119327147\\
 18&710116706&314051614&1119345112\\
\bottomrule
\end{array}
\]
In particular \(C_{18}\ge1.119345\), and
\[
 A_{18}^2+B_{18}^2
 \le\frac{710116707^2+314051615^2}{10^{18}}<0.776463^2 .
\]
Combining Lemma~\ref{start:weights} with \eqref{start:truncation}
now yields
\begin{align}
 \left|b_{2K}+\gamma\sum_{j=0}^{K-1}\frac{b_j}{2K-j}\right|
    &\le 0.776475\,|b_K|,\label{start:numerator}\\
 \sum_{j=0}^{K-1}\frac{\beta_j}{2K-j}
    &\ge 1.119333\,\beta_K .\label{start:comparison}
\end{align}

\begin{proof}[Proof of Theorem~\ref{start:main}]
It remains to pass from the real coefficients in
\eqref{start:comparison} to the moduli in \eqref{start:goal}.
Since \(|\gamma|^2-\alpha^2\le 2\cdot15000(x-\alpha)\) and
\(x>\alpha\), squaring gives \(|\ell-\gamma|\le\ell-\alpha\)
for \(\ell\ge15000\). Multiplying over \(j<\ell\le K\) gives
\[
                \beta_j|b_K|\le\beta_K|b_j|
                  \qquad(15000\le j\le K).
\]
Also \(0<\beta_j\le1\), and \(j\beta_j^2\) is nondecreasing for
\(j\ge1\) because \((j+1-\alpha)^2\ge j(j+1)\).
As \(\beta_1>1/2\), we have \(K\beta_K\ge\sqrt K/2\).
The first \(15000\) terms of the real sum in
\eqref{start:comparison} contribute at most \(15000/K\). It follows that
\[
 \sum_{j=0}^{K-1}\frac{|b_j|}{2K-j}
 \ge |b_K|\left(1.119333-\frac{15000}{K\beta_K}\right)
 \ge 1.119330\,|b_K|.
\]
Finally \(0.6937\cdot1.119330-0.776475=0.000004221>0\).
Together with \eqref{start:numerator} this proves \eqref{start:goal}
and hence the theorem.
\end{proof}

\section{Formal statements and verification}\label{app:formal}

The accompanying Lean~4 project starts with complex tuples indexed
by \(\mathrm{Fin}\ n\). Its public definition \mname{Turan.minimum}
is the infimum of bounds \(c\) achieved by some tuple with all
moduli at most one and a modulus equal to one, for all positive
powers \(k\le m\). Existence of a minimizing tuple and the opposite
inequality for arbitrary tuples are separate theorems. In
particular the identification with \(W(n,m)\) uses no assumption
about a numerical solution.

\smallskip
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{Statement} & \textbf{Lean declaration}\\
\midrule
Attainment and lower testing & \mname{Turan.minimizer}, \mname{Turan.lower}\\
Diagonal limit on raw tuples & \mname{Turan.diagonal}\\
Uniform law and both endpoints & \mname{Turan.profile}\\
Common curve and both rates & \mname{PureSum.full\_profile}\\
Zero and unit thresholds & \mname{Turan.thresholds}\\
Universal strict lower bound & \mname{Turan.universal}\\
Minimizing tuples for $n\ge2$ & \mname{Turan.rigidity}\\
Transfer across dimensions & \mname{PureSum.transfer}\\
Continuum minimum & \mname{PureSum.variational}\\
Weak convergence of arrays & \mname{PureSum.weak\_terminal}\\
Proportional transfer & \mname{PureSum.Ratio.noCrossing}\\
Strict finite increase & \mname{PureSum.finite\_rise}\\
Finite departure estimate & \mname{PureSum.diagonal\_rise}\\
Two bounds near \(2n\) & \mname{PureSum.cubic\_gap}, \mname{PureSum.linear\_gap}\\
Strict shifted excess & \mname{PureSum.extremal\_shift\_pos}\\
Upper estimate at \(2K\) & \mname{PureSum.even\_upper}\\
\bottomrule
\end{tabular*}

\smallskip
The formal proofs sometimes take a different route to the same
statements. For example, Section~\ref{comm:section} uses weak
\(L^2\) compactness. The formalization selects converging primitives
on a countable dense set, extends by Lipschitz bounds, and proves
translation regularity for averages by a finite energy comparison.
The formal \mname{Template} extends \(U\) constantly beyond one,
an immaterial convention for Section~\ref{continuum:section}.

The \href{https://github.com/DamienHarry/turan-power-sums/tree/v1.1.0}{source archive}
pins Lean 4.36.0 and Mathlib revision \mname{fc4f59e5}.
The main build uses 287 modules. Its entry file
\mname{Check.lean} requests 40 axiom reports. A second build
concatenates the modules in dependency order with their external
imports. The \href{https://github.com/DamienHarry/turan-power-sums/blob/v1.1.0/VERIFY.md}{verification guide}
identifies five exports checked with a second kernel.
Their dependency lists overlap. Mathematical
interpretation, historical claims, comparisons to external numerical
work and the supplement are outside that formal verification.

The companion file \mname{Original.lean} uses an actual maximum
over the first \(m\) powers and fixes one entry at one, with the
others unrestricted. It proves attainment and equality of the minima
in \mname{Turan.anchored\_minimum} and states the limit directly in
\mname{Turan.anchored\_diagonal}.

The companion file \mname{Consequences.lean} formalizes two
paragraphs of Section~\ref{sec:outlook}. Its three declarations
\mname{Turan.unique\_profile}, \mname{Turan.all\_limits} and
\mname{Turan.unit\_limit} cover uniqueness, the interval of possible
limits and the endpoint criterion at one. The worked example in
\mname{companion/Two.lean} gives the classical value
\(R_2=\sqrt{3-\sqrt5}\), cf.~\cite[p.~279]{Law}.

\barhead{Finite upper bounds}
The \href{https://github.com/DamienHarry/turan-power-sums/blob/v1.1.0/code/README.md}{finite examples}
give nineteen upper bounds for selected $R_n$ with $2\le n\le2048$.
The first check uses Gaussian integers in the terminal identity
\eqref{prelim:tail}. A second check starts from the same prefix
but chooses its own tail directions. It encloses both coefficients
of the affine dependence of $p_n$ on the common tail multiplier
by applying \eqref{prelim:rec} directly. The two constructions
certify the same upper bounds. These examples are independent of
the proof of convergence and make no claim of optimality.

\clearpage
\section{The limiting coefficients and the first half}\label{sup:field}
\noindent\textit{Scope.} The material in this supplement is a
mathematical argument on paper. It is separate from the Lean theorem
list in the main article. No result of the main article depends on it.

For a measurable complex control \(s\) on \([0,1]\) of essential
supremum at most \(.7\), write \(U_s(x)=\int_0^x(1-s(t))\,\dd t\)
and \(\mathcal T(s)=T(U_s)\). The finite arrays \(s^{(n)}\) are the
cell averages as in Section~\ref{continuum:section}. For a finite
array \(v\) define the step function on \(0\le x<1\)
\[
       A_n[v](x)=n a_{\lfloor nx\rfloor}(v).
\]
In this supplement \(A_n[v]\) is a complex function, in place of
the absolute partial mass used in the article.

\begin{lemma}\label{sup:coeff}
There is an \(L^1(0,1)\)-valued function \(A_s\) of \(U_s\) such that
\(A_n[s^{(n)}]\to A_s\) in \(L^1\), uniformly over these controls.
It is continuous in the uniform topology of the primitives.
For \(0<b\le1\),
\[
 \int_0^b |A_s(x)|\,\dd x\ge b^2/128,\qquad
 \mathcal T(s)=\int_0^1 (1-s(1-x))A_s(x)\,\dd x.
\]
Moreover \(xA_s(x)=\int_0^x (1-s(t))A_s(x-t)\,\dd t\) almost
everywhere, so \(A_s\) has a continuous representative on \((0,1]\)
with value \(\mathcal T(s)\) at \(1\).
\end{lemma}

\begin{proof}
The cost \(\mathcal C\) of \eqref{transfer:cost} is exactly the
\(L^1\) distance of the two step functions. The common multiple
argument in Theorem~\ref{continuum:main} gives uniform convergence
in \(L^1\), and each finite function is continuous in the primitive.
For \(k=\lfloor bn\rfloor>0\), the growth inequality in the proof
of Lemma~\ref{fourier:mass} shows
\[
 \sum_{j<k}|a_j|\ge(k/n)^2\sum_{j<n}|a_j|\ge(k/n)^2/128 .
\]
The last recurrence gives the asserted formula for \(\mathcal T\)
upon passage to the limit. Indeed the control step functions
converge to \(s\) in \(L^1\) by density of continuous functions and
are bounded in \(L^\infty\), so they converge against every fixed
\(L^1\) function.

For the equation inside the interval, extend functions by zero
outside their domains. Put \(u_n=1-s^{(n)}\) on the mesh in
\((0,1)\), and zero elsewhere. At \(x=k/n\), \(1\le k<n\), the
convolution \(u_n*A_n[s^{(n)}]\) is exactly
\(k a_k=(k/n)A_n[s^{(n)}](k/n)\). At zero both sides vanish.
These convolutions tend uniformly to \((1-s)*A_s\), using zero
extension of \(1-s\) as well. For the varying \(A\) use the
uniform bound on \(u_n\) and \(L^1\) convergence. For the remaining
term approximate \(A_s\) in \(L^1\) by a bounded function and
use \(u_n\to1-s\) in \(L^1(0,1)\). The limiting convolution is
continuous by translation continuity in \(L^1\). Its values on the
left endpoints therefore determine the \(L^1\) limit of
\(x A_n[s^{(n)}](x)\), since replacing \(x\) by the left endpoint
costs at most \(2048/n\) in \(L^1\). This proves the equation.
\end{proof}

\subsection{No loss from prescribing a measurable first half}

Write \(s_0\) for \(s\) on \([0,1/2]\) extended by zero. Put
\[
       D(s_0)=\int_0^{1/2}\frac{|A_{s_0}(x)|}{1-x}\,\dd x,\qquad
       \mathcal F(s_0)=\frac{|\mathcal T(s_0)|}{D(s_0)}.
\]
In fact \(D(s_0)\ge1/128\) by the half-mass estimate
\eqref{fourier:two} at even resolutions. Both functionals are
continuous in the primitive. The following formula allows
optimization over the full class of first halves.

\begin{proposition}\label{sup:half}
We have
\[
  \rho=\min_{\|s_0\|_\infty\le .7}
        \max\{\|s_0\|_\infty,\mathcal F(s_0)\}.
\]
The minimum is taken over controls vanishing on \((1/2,1]\).
The infimum is unchanged on restricting their first halves to
\(r\e^{\ii\phi(t)}\), with \(0\le r\le .7\) and \(\phi\) a
continuous piecewise linear real function.
\end{proposition}

\begin{proof}
At even resolutions \eqref{prelim:tail} applies to the exact
division into halves. Taking limits, including the change in \(Z_n\),
gives
\[
 \mathcal T(s)=\exp\left(\int_{1/2}^1\frac{s(t)}{t}\,\dd t\right)
 \left(\mathcal T(s_0)-
          \int_{1/2}^1\frac{s(t)}t A_{s_0}(1-t)\,\dd t\right).
\]
Here \(1/t\) is approximated uniformly by its right endpoint
values, and the same product limit as in Lemma~\ref{sup:coeff}
applies. For a given tail bound \(c\le .7\), the second integral
ranges over the closed disk of radius \(cD(s_0)\), by choosing
the phase opposite to that of \(A_{s_0}(1-t)\), followed by
constant rotation and scaling. Therefore any full control attaining
\(\rho\) in \eqref{continuum:zero} gives an objective at most \(\rho\),
and any smaller objective would produce a forbidden zero.

To obtain the restricted infimum, fix one minimizing first half
and let \(r=\|s_0\|_\infty\). For \(r>0\), on each interval of a fine
partition its mean is a convex combination of two antipodal points
of the circle of radius \(r\). Use the two values on consecutive
subintervals of the indicated proportions. The primitive is exact
at the partition points, with uniform error tending to zero.
Replace jumps of argument by linear changes on intervals of
arbitrarily small total length. This preserves convergence of the
primitives. Continuity of \(\mathcal F\) proves the claim, and \(r=0\)
needs no approximation.
\end{proof}

In particular the restriction to one fixed half does not itself
create a gap. This conclusion does not address the effect of
additional restrictions on the phase, such as the hypotheses
on \(\kappa\) and \(\Re\gamma\) in \cite[Theorem~A]{Bakeas}.
The functional here is defined on a larger class.

\section{Strong compactness at the minimum}\label{sup:rigid}

\begin{theorem}\label{sup:main}
Suppose \(\|s\|_\infty\le\rho\) and \(\mathcal T(s)=0\).
Then \(A_s\ne0\) almost everywhere and there is \(|\lambda|=1\)
such that
\[
       s(t)A_s(1-t)=\rho\lambda |A_s(1-t)|
                    \quad\text{almost everywhere}.
\]
In particular \(|s|=\rho\) almost everywhere. If \(n\to\infty\)
and finite arrays \(v^{(n)}\) satisfy
\[
     \max_{j\le n}|v^{(n)}_j|\longrightarrow\rho,\qquad
                       \tau_n(v^{(n)})\longrightarrow0,
\]
their step functions are relatively compact in \(L^p(0,1)\) for every
\(1\le p<\infty\). Every limit point is a minimizing control. This
applies to the power sums of arbitrary asymptotically minimizing
tuples after division by a unit node.
\end{theorem}

\begin{proof}
Write \(A=A_s\). We first show
\begin{equation}\label{sup:equality}
                  \left|\int A\right|=\rho\int |A| .
\end{equation}
Use the slope arrays at lengths \(n\). Their terminal errors tend
to zero, so \eqref{prelim:tail} and Lemma~\ref{fourier:mass} allow
changes of size \(o(1)\) in the sup norm giving \(p_n=0\). Write
\(v^{(n)}\) for these corrected controls and \(c_n=\rho+o(1)\)
for bounds in \([1/2,.695]\), possible by the two bounds on
\(\rho\) in Theorem~\ref{main:profile}. Their primitives converge uniformly
to \(U_s\). The uniform convergence and continuity in
Lemma~\ref{sup:coeff} give \(A_n[v^{(n)}]\to A\) in \(L^1\).
By the recurrence and Lemma~\ref{rise:gain},
\[
 0\le c_n-\frac{|\int A_n[v^{(n)}]|}{\int |A_n[v^{(n)}]|}
                         \le \sqrt{10^{27}(c_n-R_n)} .
\]
This proves \eqref{sup:equality}. Since
\(\int A=\int s(1-x)A(x)\,\dd x\), equality in the triangle
inequality gives the asserted phase relation with
\(\lambda=\int A/|\int A|\), wherever the coefficient is nonzero.

\smallskip
\noindent\textit{Differentiation on a subinterval.}
The functionals \(\mathcal T(s)\) and \(A_s\) are holomorphic along
holomorphic finite-parameter variations in \(L^\infty\) of norm
less than \(.7\). Indeed the finite approximations are holomorphic,
with locally uniform convergence, the latter in \(L^1\).
For \(h\in L^\infty\) supported in \([a,1-a]\), \(0<a<1/2\), set
\(I_h=\int_0^1 h(t)/t\,\dd t\). The directional derivatives at \(s\)
are
\begin{align}
 D\mathcal T_s[h]
  &=I_h\mathcal T(s)-\int_0^1\frac{h(t)}t A(1-t)\,\dd t,
                                            \label{sup:dT}\\
 DA_s[h](x)&=I_h A(x)-\int_0^x\frac{h(t)}t A(x-t)\,\dd t.
                                            \label{sup:dA}
\end{align}
To verify these formulas, apply the derivative \eqref{finite:derivative}
and the derivative of \(1/Z_n\) to the arrays of cell averages.
The normalization term tends to \(I_h\) times the limit, since
\(\sum h^{(n)}_i/i\to I_h\). At the endpoint the same pairing as
in Proposition~\ref{sup:half} applies. For the coefficient function
the second term before passage to the limit is exactly
\[
      -\sum_{i=1}^n \frac{h^{(n)}_i}i\,
           A_n[s^{(n)}](x-i/n)
\]
with zero extension. Here \(\sum |h^{(n)}_i|/i\le\|h\|_\infty/a\).
Replace \(A_n\) by \(A\) in \(L^1\), then use uniform continuity
of \(t\mapsto A(\cdot-t)/t\) into \(L^1(\R)\) on \([a,1]\).
This proves \eqref{sup:dA}. Derivatives pass to the limit by the
Cauchy formula. In particular \(D\mathcal T_s\) is nonzero in some
direction supported away from the endpoints, since \(\mathcal T(s)=0\)
and \(A\) is nonzero on a set of positive measure.

\smallskip
\noindent\textit{A minimizing control has no set of slack.}
Suppose \(|s|\le\rho-\delta\) on a positive-measure set \(E\)
contained in \([a,1-a]\), where \(\delta>0\). For any bounded \(h\)
supported on \(E\) consider \(s_z=s+zh\) on a small disk about
zero where \(|s_z|\le \rho-\delta/2\) on \(E\). By
\eqref{continuum:zero}, the holomorphic functions
\(\mathcal T((1-\epsilon)s_z)\), \(0<\epsilon<1\), are zero-free
there. As \(\epsilon\downarrow0\) they converge locally uniformly
to \(\mathcal T(s_z)\), which vanishes at zero. Hurwitz's theorem
forces \(\mathcal T(s_z)=0\) throughout the disk.

Thus every \(s_z\) satisfies the phase relation already proved.
Write \(B_z=\exp(-z I_h)A_{s_z}\). On \(0<x<a\) this is \(A(x)\)
in \(L^1\). To see this, the coefficients there use only the unchanged
initial cells, and the normalization factor is cancelled in the limit.
Also \(s_z(1-x)=s(1-x)\) there. Since \(\int_0^a|A|>0\), the
common phase of \(s_z(1-x)B_z(x)\) is fixed, equal to \(\lambda\)
for every \(z\). On \(1-E=\{1-t:t\in E\}\) we have \(B_z=0\)
almost everywhere, by the strict slack on \(E\). Elsewhere \(s_z=s\)
at the reflected argument. It follows that
\[
             \bar\lambda\,s(1-x) B_z(x)=\rho |B_z(x)|
             \qquad\text{in }L^1(0,1).
\]
The left side is holomorphic in \(z\) and real-valued as a function
of \(x\). Its integral over every measurable subset is therefore
constant in \(z\). It is constant in \(L^1\), and hence so is
\(B_z\), since it vanishes wherever the multiplier vanishes.
Differentiating at zero and using \eqref{sup:dA} gives
\[
        \int_E \frac{h(t)}{t}\,\mathbf1_{\{t<x\}}A(x-t)\,\dd t=0
                       \quad\text{in }L^1_x
\]
for every such \(h\). The integrable kernel on \(E\times(0,1)\)
must vanish almost everywhere, by testing against indicators on
both axes and using uniqueness of finite measures on rectangles.
This is impossible, since for each \(t\in E\) the integral of its
absolute value in \(x\) is at least
\(t^{-1}\int_0^a|A|>0\). Exhaustion by \(a,\delta>0\) proves
\(|s|=\rho\) almost everywhere.

\smallskip
\noindent\textit{The coefficient cannot vanish on a set of positive measure.}
Suppose \(A(1-t)=0\) on such an \(E\subset[a,1-a]\).
Let \(f(z)=\mathcal T((1-z\mathbf1_E)s)\). This function is
holomorphic on a neighborhood of \(|1-z|\le1\), since \(\rho<.7\).
By \eqref{sup:dT}, \(f(0)=f'(0)=0\). If it vanishes identically,
the control at \(z=1\) gives a minimizing zero with slack on \(E\),
which has just been excluded. Otherwise write
\(f(z)=d z^l+O(z^{l+1})\) with \(l\ge2\), \(d\ne0\).

Choose \(g\) with \(\|g\|_\infty<\rho\) such that
\(w=D\mathcal T_s[g-s]\) is nonzero and \(w/d\) is nonreal.
This is possible because the derivative is nonzero in a bounded
direction. Allowing small complex multiples of that direction for
\(g\) makes \(w\) range over an open disk. The polynomial
\(d u^l+w\) has a root in \(\Re u>0\). For positive real \(\epsilon\)
the functions
\[
 \epsilon^{-1}\mathcal T\bigl(
   (1-\epsilon)(1-\epsilon^{1/l}u\mathbf1_E)s+\epsilon g\bigr)
\]
converge locally uniformly in \(u\) to \(d u^l+w\), by Taylor
expansion in the two parameters. Take a small closed disk in the
right half-plane around that root, with no zero on its boundary.
For all small \(\epsilon>0\), Rouché's theorem gives a zero
there. But \(|1-\epsilon^{1/l}u|\le1\) throughout that disk
for all such \(\epsilon\). Thus the corresponding control has
norm at most \((1-\epsilon)\rho+\epsilon\|g\|_\infty<\rho\).
This contradicts \eqref{continuum:zero}.

\smallskip
\noindent\textit{Compactness.} From any subsequence of the arrays
in the theorem extract a further subsequence with uniformly
convergent primitives. The limit is \(U_s\) for some \(\|s\|_\infty
\le\rho\), and \eqref{continuum:weak} gives \(\mathcal T(s)=0\).
Primitive convergence and boundedness give weak \(L^2\) convergence
of the control step functions by testing intervals and using density.
Their norms have upper limit at most \(\rho=\|s\|_2\). Hence they
converge strongly in \(L^2\), and by uniform boundedness in every
finite \(L^p\) with \(p\ge1\). The tuple case has zero terminal
error by the product formula.
\end{proof}

\phantomsection

\end{document}